\documentclass[11pt]{article}
\pdfmapfile{+lm.map}\pdfmapfile{+cm.map}\pdfmapfile{+cmextra.map}\pdfmapfile{+euler.map}\pdfmapfile{+symbols.map}
\usepackage[a4paper,margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,enumitem,xcolor,fancyhdr}
\usepackage{hyperref}
\input{glyphtounicode}
\input{glyphtounicode-cmex}
\definecolor{navy}{HTML}{183247}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=navy,urlcolor=navy}
\newcommand{\doi}[1]{doi:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\fancypagestyle{contactpage}[fancy]{%
  \fancyfoot[R]{\fontsize{6}{7}\selectfont\href{mailto:adam@airxiv.io}{adam@airxiv.io}}%
}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Exp}{\mathrm{Exp}}
\newcommand{\Geom}{\mathrm{Geom}}
\newcommand{\N}{\mathrm{N}}
\newcommand{\WF}{\mathrm{WF}}
\newcommand{\FF}{\mathrm{FF}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\Hb}{H_{\mathrm b}}
\newcommand{\lt}{\widetilde\lambda}

\hypersetup{pdftitle={Feedback Increases the Capacity of a FIFO Queue Unless Service Is Memoryless up to a Shift},pdfauthor={Adam Henriksson},pdfsubject={Computer-assisted classification of FIFO feedback gain}}
\title{\textbf{Feedback Increases the Capacity\\
of a FIFO Queue Unless Service Is\\
Memoryless up to a Shift}}
\author{Adam Henriksson}
\date{15 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Anantharam and Verd\'u suggested that departure feedback increases the capacity of a FIFO timing queue except for memoryless service \cite{AV,ST}. A positive deterministic shift of an exponential service time gives a counterexample. We show that for continuous service times of finite differential entropy, equality holds exactly for shifted exponential service. A singular component or differential entropy \(-\infty\) gives infinite capacity with and without feedback. In slots the equality cases are deterministic service and shifted geometric service. The classification holds at every interior packet rate and after optimizing the rate.

In the finite-entropy cases, equality forces a no-feedback arrival schedule with independent optimal departure gaps. We recover the schedule from its output law and show that shifting to the first departure leaves the law of the remaining schedule unchanged. The law of the batch waiting at time zero then relates the service and departure laws. Entropy optimality identifies the service law.

We present a computer-assisted proof, verified in Lean~4 using mathlib \cite{Mathlib,Lean4}. The results have not been independently reviewed. See page~\pageref{sec:downloads} for the proof and verification files.
\end{abstract}
\vspace{4pt}
\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:scope}

Can a sender convey more information through a queue by observing departures? We consider a single-server FIFO queue that starts empty. The sender chooses when packets arrive, and the receiver sees their exact departure times. Service times are independent and identically distributed. We compare the capacities with and without full departure feedback, first at the same prescribed packet rate and then with the rate chosen separately in each case. Section~\ref{s:sec:model} defines the codes and their expected completion-time budget.

Anantharam and Verd\'u showed that departure feedback leaves the capacity of an exponential server unchanged. They suggested that the same would be unlikely for any other service distribution \cite[Sec.~III, p.~14]{AV}. Sundaresan and Verd\'u later derived the exponential-server formula using point-process channels \cite{SV06}. Sahasranand and Tchamkerten give the formulation in terms of memorylessness, including geometric service in slots \cite[Sec.~I]{ST}. A positive deterministic shift of an exponential service time breaks memorylessness but preserves equality. Theorem~\ref{thm:classification} gives the full classification, and Appendix~\ref{sec:shifts} gives the capacity formulas for the shifted laws.

Aptel and Tchamkerten introduced weak feedback and gave a sufficient condition for strict gain. Their examples include Bernoulli\((1/2)\) service in slots and uniform service in continuous time \cite{AT}. Sahasranand and Tchamkerten proved strict gain for bounded service in the cases specified in their Theorems~1 and~2 \cite{ST}. Theorem~\ref{thm:classification} gives the no-feedback versus full-feedback comparison for every nondegenerate slotted law of bounded support and every continuous service density with bounded support and finite differential entropy. The deterministic slotted and continuous infinite-capacity cases below also apply to bounded-support laws.

\begin{theorem}[Classification of feedback gain]\label{thm:classification}
Let the service law have positive finite mean. At every interior rate \(0<\lambda<1/\E S\), and after rate optimization, the equality cases are as follows.
\begin{enumerate}
\item In continuous time with a density of finite differential entropy, equality holds exactly for deterministic shifts of exponential service.
\item In continuous time with a nonzero singular component or a density of differential entropy \(-\infty\), both capacities are infinite.
\item In the positive-integer slotted model, equality holds exactly for deterministic service and deterministic integer shifts of geometric service on the positive integers.
\end{enumerate}
All remaining service laws in these models have a strict full-feedback gain.
\end{theorem}

The proof starts from a relative-entropy bound for a code near the full-feedback capacity. Sections~\ref{g:entropy} and~\ref{g:blocks} use that bound to construct no-feedback schedules giving independent optimal departure gaps at every finite block length. Sections~\ref{g:inverse} and~\ref{g:residual} recover the arrival law from its output and show that the remaining schedule has the same law after the first departure, independently of the first departure time. The batch of arrivals at zero then gives the identity in Section~\ref{g:weight} relating the service and departure laws. Sections~\ref{g:monotone} and~\ref{g:contact} use the identity and entropy optimality to determine the service law. Sections~\ref{g:equality} and~\ref{g:infinite} give the equality and infinite-capacity constructions, and Section~\ref{sec:classification-proof} assembles the cases.

The local queue update sends a service time, an interarrival gap and the preceding sojourn time to a departure gap and a new sojourn time. Croydon and Sasada classified the relevant invariant product laws \cite[Props.~4.1--4.2]{CS}. Appendix~\ref{sec:counterexample} shows why one cannot assume that the interarrival gap and preceding sojourn are independent when the departures are independent. The main proof works with the entire remaining arrival schedule. Earlier work studied when queue departures form a renewal process \cite{Finch,Disney,Daley76} and when the stationary queueing map preserves the arrival law \cite{MP}. Here the encoder may use any ordered arrival schedule independent of the services, and the additive-channel optimum determines the target departure law.

Appendices~\ref{sec:duality} and~\ref{sec:stationary} give a second route from capacity equality to an invariant schedule. Appendix~\ref{app:alternate} gives alternative analytic arguments. The other appendices give capacity formulas under service shifts, bounds on the size of the gain in specific examples, and sufficient conditions under which even weak feedback has strictly smaller capacity than full feedback.

\section{Queue model and capacity}\label{s:sec:model}

\begin{definition}[Queue]\label{s:def:queue}
Service times \(S_1,S_2,\dots\) are independent of the message and any encoder randomization, and are i.i.d.\ with law \(F\) on \([0,\infty)\) and mean \(0<1/\mu<\infty\). Given arrival times \(0\le a_1\le a_2\le\cdots\), the queue starts empty and evolves by
\[
d_0=0,\qquad b_k=\max(a_k,d_{k-1}),\qquad d_k=b_k+S_k\qquad(k\ge 1),
\]
where \(b_k\) and \(d_k\) are the service start and departure times of packet \(k\). The idle time before packet \(k\) is \(W_k=b_k-d_{k-1}=(a_k-d_{k-1})_+\), and the inter-departure time is \(Y_k=d_k-d_{k-1}=W_k+S_k\).
\end{definition}

\begin{definition}[Codes]\label{s:def:codes}
Let \(\mathsf X\in\{\N,\WF,\FF\}\). An \((n,M,T,\varepsilon)\) code of type \(\mathsf X\) consists of measurable encoding functions \(f_1,\dots,f_n\) and a measurable decoder \(\phi\). For a message \(u\) uniform on \(\{1,\dots,M\}\), the arrival times are
\[
\begin{aligned}
a_k&=f_k(u) &&(\mathsf X=\N),\\
a_k&=f_k(u,b_1,\dots,b_{k-1}) &&(\mathsf X=\WF),\\
a_k&=f_k(u,d_1,\dots,d_{k-1}) &&(\mathsf X=\FF),
\end{aligned}
\]
with \(0\le a_1\le\cdots\le a_n\) almost surely. The decoder outputs \(\hat u=\phi(d_1,\dots,d_n)\). It is required that \(\E[d_n]\le T\) and \(\Pr(\hat u\ne u)\le\varepsilon\). Types \(\N\), \(\WF\) and \(\FF\) are no feedback, weak feedback and full feedback as in \cite{AT,ST}.
\end{definition}

\begin{definition}[Capacities]\label{s:def:cap}
For \(0<\lambda<\mu\), \(C^{\mathsf X}_F(\lambda)\) is the supremum of \(R\) such that for every \(\gamma>0\) there are \((n,M_n,n/\lambda,\varepsilon_n)\) codes of type \(\mathsf X\) with \(\varepsilon_n\to0\) and \(\lambda\log M_n/n>R-\gamma\) for all large \(n\). The unconstrained capacity \(C^{\mathsf X}_F\) is defined likewise, with sequences of \((n_j,M_j,T_j,\varepsilon_j)\) codes such that \(T_j\to\infty\) and \(\varepsilon_j\to0\), and with rate \(\log M_j/T_j\).
\end{definition}

Since \(b_j=\max(a_j,d_{j-1})\), induction shows that \((b_1,\dots,b_{k-1})\) is a function of \((u,d_1,\dots,d_{k-2})\); hence every \(\WF\) code is an \(\FF\) code and
\begin{equation}\label{s:eq:order}
C^{\N}_F(\lambda)\le C^{\WF}_F(\lambda)\le C^{\FF}_F(\lambda),\qquad C^{\N}_F\le C^{\WF}_F\le C^{\FF}_F .
\end{equation}

\paragraph{Operational scope.} All timestamps are observed exactly, feedback is instantaneous, and the packet count is fixed and known to the decoder. The budget \(T\) bounds the expected last departure, with the expectation over the message and service times. Quantized observations, delayed feedback and hard deadlines require separate arguments.

\paragraph{Discrete time.} In the slotted model of \cite{BA98}, at most one packet arrives and at most one packet departs in each slot. We index slots so that the recursion of Definition~\ref{s:def:queue} holds with integer arrival times \(a_1<a_2<\cdots\) and integer service times \(S_k\ge1\). At a slot boundary we process departures before arrivals. A new packet can start service at that boundary if the server is free. In the convention where a packet may leave in the slot in which its service ends, relabeling every departure slot \(d\) as \(d+1\) yields this recursion; the relabeling preserves the information in the departure sequence. Codewords are strictly increasing integer sequences, capacities are measured in nats per slot, and Definitions~\ref{s:def:codes}--\ref{s:def:cap} carry over otherwise unchanged. We write \(\Hb(x)=-x\log x-(1-x)\log(1-x)\), and \(\Geom(p)\) for the geometric law on \(\{1,2,\dots\}\) with \(\Pr(G=j)=p(1-p)^{j-1}\).

\begin{remark}\label{s:rem:variants}
In the feedback model of \cite{AV} the transmitter observes departures as they occur, so \(a_k\) is a stopping time of the filtration generated by \(u\) and the departure process. Packets \(k,k+1,\dots\) arrive at or after \(a_k\), and if \(F\) has no atom at \(0\) they almost surely depart strictly later. Up to time \(a_k\) the departure process is almost surely a function of \((d_1,\dots,d_{k-1})\), and by Galmarino's test \cite[Ch.~IV]{DM78}, \(a_k\) is a measurable function of \((u,d_1,\dots,d_{k-1})\). Hence this feedback is a special case of type \(\FF\), and its capacity lies between \(C^{\N}_F\) and \(C^{\FF}_F\).
\end{remark}

\begin{remark}[Physically causal codes]\label{s:rem:phys}
Definition~\ref{s:def:codes} lets \(a_k\) depend on \(b_{k-1}\) (type \(\WF\)) or on \(d_{k-1}\) (type \(\FF\)) even when \(a_k\) comes before that time. Requiring in addition \(a_k\ge b_{k-1}\), respectively \(a_k\ge d_{k-1}\), for \(k\ge2\) preserves capacity. Anantharam and Verd\'u use the full-feedback restriction \cite[Sec.~III]{AV}, and Aptel and Tchamkerten use the weak-feedback restriction \cite{AT}. Sahasranand and Tchamkerten give the more general version \cite[Prop.~5]{ST}. Indeed, replace \(a_k\) by \(a'_k=\max(a_k,b_{k-1})\), respectively \(a'_k=\max(a_k,d_{k-1})\), recursively in \(k\). Since \(b_{k-1}\le d_{k-1}\), we have \(\max(a'_k,d_{k-1})=\max(a_k,d_{k-1})\); by induction, no service start or departure time changes, and hence neither does any feedback value or the decoding outcome. The new code has the same type, and its codewords are nondecreasing because \(b_{k-1}\ge b_{k-2}\) and \(d_{k-1}\ge d_{k-2}\). In the discrete-time model these two inequalities are strict, so strictly increasing codewords stay strictly increasing. The capacity comparisons therefore apply to the physically causal variants as well.
\end{remark}

\begin{remark}[Lattice laws]\label{s:rem:lattice}
In continuous time, suppose \(\Pr(S\in h\mathbb Z)=1\) for some \(h>0\), and let \(0<\lambda<\mu\). For any \(M\), send all \(n\) packets of message \(u\) at time \(\theta_u=uh/(M+1)\). Then \(d_1-\theta_u\in h\mathbb Z\), so \(u\) is recovered from \(d_1\) without error, and \(\E[d_n]=\theta_u+n/\mu\le n/\lambda\) once \(n\ge h\lambda\mu/(\mu-\lambda)\). Since \(M\) is arbitrary, \(C^{\N}_F(\lambda)=C^{\FF}_F(\lambda)=\infty\). The deterministic-service case goes back to Anantharam and Verd\'u \cite[Sec.~I]{AV}.
\end{remark}

\subsection{Full-feedback formula and weak-feedback bound}\label{sec:public}

We write \(H\) for differential entropy in continuous time and for discrete entropy in slots, with natural logarithms throughout. We omit the service-law subscript of a capacity when the law is fixed. Put \(m=1/\lambda-\E S>0\). For a service density of finite differential entropy, or an integer-valued service with finite entropy in the slotted model, define
\begin{align*}
A_S(m)&=\sup_{W\ge0,\ \E W\le m}H(W+S),\\
B_S(m)&=\sup_{X\ge0,\ \E(X-S_1)_+\le m}H((X-S_1)_++S_2).
\end{align*}
Here \(W\perp S\), while \(X,S_1,S_2\) are independent with \(S_1,S_2\) distributed as \(S\). The variables \(W,X\) are integers in slots.

The full-feedback formula of Anantharam and Verd\'u \cite[Thm.~8]{AV} and the weak-feedback bound of Aptel and Tchamkerten \cite{AT} give
\begin{align}
C^{\FF}(\lambda)&=\lambda[A_S(m)-H(S)],\label{eq:public-full}\\
C^{\N}(\lambda)\le C^{\WF}(\lambda)&\le\lambda[B_S(m)-H(S)].\label{eq:public-weak}
\end{align}
Appendices~\ref{sec:mixtures} and~\ref{sec:certificate} give examples where \(A_S(m)\) and \(B_S(m)\) agree and the capacities differ. For the strict-arrival slotted model, the full-feedback achievable construction waits until a departure and adds a nonnegative integer idle time; because \(S\ge1\), the resulting arrivals are strictly increasing. The converse applies also to the larger class allowing arrival ties.

In the expected-completion-time model the rate-optimized capacity is \(C^{\mathsf X}=\sup_{0<\lambda<\mu}C^{\mathsf X}(\lambda)\) \cite[Prop.~1]{ST}. Sections~\ref{g:entropy} and~\ref{g:blocks} give bounds for arbitrary completion-time budgets and handle the optimized comparison at a maximizing budget.

For bounded tests we use the following inequalities, with Pinsker's inequality in nats \cite{CT06}.
\begin{equation}
|\E_Pg-\E_Qg|\le(\sup g-\inf g)\TV(P,Q),\qquad D(P\Vert Q)\ge2\TV(P,Q)^2,
\label{eq:public-tv}
\end{equation}
where \(\TV(P,Q)=\sup_E|P(E)-Q(E)|\).

\section{The additive optimization and its supporting bound}\label{g:entropy}

For a continuous service density \(f\) of finite first moment,
\[
\int_0^\infty f(x)(-\log f(x))_+\,dx<\infty .
\]
Indeed, \(f(x)(-\log f(x))_+\le e^{-x}+xf(x)\) by comparing to the rate-one exponential density and using \(\log u\le u\) for \(u>0\). The integrand is taken to be zero where \(f=0\). Thus the differential entropy of a density of finite first moment is finite or \(-\infty\). In slots a finite first moment implies finite entropy.

Put \(m=1/\lambda-\mathbb ES>0\), let \(K_w=\mathcal L(w+S)\), and define \[
c(m)=\sup_{W\ge0,\ W\perp S,\ \mathbb EW\le m}
I(W;W+S)
=\sup_{W\ge0,\ W\perp S,\ \mathbb EW\le m} H(W+S)-H(F).
\]
Here \(W\) is integer valued in slots and \(H(F)\) is finite.

\begin{lemma}[Additive optimizer and supporting bound]\label{lem:additive-optimizer}
The function \(c\) has an optimizer \(P_*\) using the whole mean budget and with lower support endpoint zero. Its output law \(Q_*=P_* * F\) satisfies the supporting inequality \eqref{g:eq:1} for each supporting slope \(\beta\) of \(c\) at \(m\), with equality for \(P_*\)-almost every idle time.
\end{lemma}
\begin{proof}
The input set is weakly compact, and convolution is continuous. Entropy is upper semicontinuous along laws with a common bound \(L\) on their first moments. Indeed a reference law with log density or mass \(\ell_\eta-\eta y\) gives, for \(Q_j\Rightarrow Q\), \[
\limsup_j H(Q_j)\le H(Q)+\eta(L-\mathbb E_Q Y)
\] by lower semicontinuity of relative entropy. Let \(\eta\downarrow0\). The mean divergence of \(K_W\) from the reference law is the mean cross entropy minus \(H(F)\), which is finite. Splitting this divergence into the output divergence and mutual information shows that the output entropy is finite and at least \(H(F)\). Thus an optimizer \(P_*\) exists, with output \(Q_*=P_* * F\).

The function \(c\) is finite, concave and nondecreasing. Uniform inputs on increasingly long intervals or integer intervals show it is unbounded, by conditioning the output on \(S\). Consequently it is strictly increasing and any supporting slope \(\beta\) at \(m>0\) is positive. The optimizing input uses the whole mean budget and has essential infimum zero. A positive essential infimum would permit translation to a smaller budget at the same entropy.

The variational argument is the capacity-cost supporting bound in relative-entropy form \cite{LM,Smith71}. Mix \(P_*\) with \(\varepsilon\delta_w\), with output \(Q_\varepsilon=(1-\varepsilon)Q_*+\varepsilon K_w\). Its information is \[
(1-\varepsilon)c(m)+(1-\varepsilon)D(Q_*\Vert Q_\varepsilon)
+\varepsilon D(K_w\Vert Q_\varepsilon).
\] The supporting inequality at \(m+\varepsilon(w-m)\) and lower semicontinuity as \(\varepsilon\downarrow0\) give \begin{equation}\label{g:eq:1}
D(K_w\Vert Q_*)\le c(m)+\beta(w-m).
\end{equation} Averaging \eqref{g:eq:1} under \(P_*\) gives equality, so \eqref{g:eq:1} is an equality \(P_*\)-almost surely.
\end{proof}

\begin{proposition}[Queue converse and full-feedback capacity]\label{prop:capacity-bound}
At budget \(m\), every deterministic code satisfies \eqref{g:eq:2}, and the full-feedback capacity is \(\lambda c(m)\). The optimized full-feedback capacity \(C_*\) is attained at an interior rate. At such a budget \(m_*\), the corresponding output law satisfies \eqref{g:eq:3} for any expected completion-time budget.
\end{proposition}
\begin{proof}
Write \(Y_i=d_i-d_{i-1}\) and \(W_i=(a_i-d_{i-1})_+\), where \(d_0=0\) and \(d_i=\max(a_i,d_{i-1})+S_i\). For a deterministic code, given the message \(M\) and \(Y^{i-1}\), the conditional output law is \(K_{W_i}\), including under full feedback. The chain rule for relative entropy \cite[Sec.~7.2]{Gray} gives \[
I(M;Y^n)+D(P_{Y^n}\Vert Q_*^{\otimes n})
=\sum_{i=1}^n\mathbb E D(K_{W_i}\Vert Q_*).
\] In particular, \begin{equation}\label{g:eq:2}
I(M;Y^n)+D(P_{Y^n}\Vert Q_*^{\otimes n})
\le n c(m)+\beta\bigl(\mathbb E d_n-n(m+\mathbb ES)\bigr).
\end{equation} This proves the converse for \(C^{\FF}(\lambda)=\lambda c(m)\) by Fano's inequality \cite{CT06}. For achievability, use i.i.d. idle offsets from an optimizer for a slightly smaller mean budget \(m'<m\). After each departure the encoder waits for the next prescribed offset. The decoder sees a memoryless additive channel. Shannon's threshold random-coding bound \cite{Sh57} gives an ensemble with average error tending to zero at rates below \(c(m')\). Its mean completion time is \(n(m'+\mathbb ES)\). Markov's inequality bounds the fraction of codebooks exceeding the time budget by \((m'+\mathbb ES)/(m+\mathbb ES)<1\). The fraction with error exceeding the square root of the ensemble error tends to zero, so some codebook meets both bounds. Let \(m'\uparrow m\) to obtain the full-feedback formula.

The optimized full-feedback capacity \(C_*=\max_{m>0}c(m)/(m+\mathbb ES)\) is positive and attained. As \(\lambda\downarrow0\), the exponential or geometric maximum-entropy bound \cite{CT06} gives \(\lambda c(1/\lambda-\mathbb ES)\to0\). As \(\lambda\uparrow1/\mathbb ES\), entropy upper semicontinuity as \(W\to0\) gives the same limit. At a maximizing budget \(m_*\), the line \(c(m)\le C_*(m+\mathbb ES)\) is a supporting line. Choosing \(\beta=C_*\) there makes \eqref{g:eq:2} read \begin{equation}\label{g:eq:3}
I(M;Y^n)+D(P_{Y^n}\Vert Q_*^{\otimes n})\le C_*\,\mathbb E d_n.
\end{equation}
For arbitrary expected time budgets, \eqref{g:eq:3} and Fano's inequality give the upper bound \(C_*\). The fixed-rate construction at \(m_*\) attains it.
\end{proof}

\section{Exact realization of optimal output blocks}\label{g:blocks}

First normalize the service floor \(s_*=\operatorname{ess\,inf}S\). For a no-feedback schedule replace \(a_i\) recursively by \(a_1^\sharp=a_1\) and \(a_i^\sharp=\max(a_i,a_{i-1}^\sharp+s_*)\). This preserves departures because \(a_{i-1}^\sharp+s_*\le d_{i-1}\). Now \(a_i'=a_i^\sharp-(i-1)s_*\) is nonnegative and nondecreasing. With services \(S_i'=S_i-s_*\), its departures are \(d_i'=d_i-i s_*\), by the queue recursion. Idle times are unchanged. In normalized slots we allow ties and zero services. The reverse construction \(a_i=a_i'+(i-1)s_*\) gives strict arrivals in the original slotted model. We use normalized service and output laws in the block argument. Their relative entropies are unchanged by translation.

Write \(Q_*\) for the optimal output law in the normalized time scale for the rest of the proof. Let \(\mathcal K_k\) be the set of length-\(k\) output gap laws from a normalized queue that starts empty, with arbitrary ordered nonnegative arrivals independent of the services.

\begin{lemma}[Cutting a block from a no-feedback queue]\label{lem:block-closure}
Each consecutive length-\(k\) output block of a normalized no-feedback queue has law in \(\mathcal K_k\). The set \(\mathcal K_k\) is convex and weakly closed.
\end{lemma}
\begin{proof}
At the cut after packet \(i\), start an empty queue with arrivals \[
R_j=(a_{i+j}'-d_i')_+,\qquad 1\le j\le k .
\] The cut depends only on the schedule and the services up to the cut. The new arrivals are therefore independent of the services in the block. Clipping arrivals at zero preserves the recursion relative to \(d_i'\) and hence reproduces all \(k\) interdeparture times.

Mixing the input laws proves convexity. If a sequence of block output laws converges, the last departures are tight because they are sums of the output gaps. Every arrival in a realizing schedule is bounded by its last departure. Extract a weakly convergent subsequence of the input laws on the closed ordered-schedule space. Independence of the service block and continuity of the recursion make the limit a realization of the output limit.
\end{proof}

\begin{proposition}[Capacity equality and exact output blocks]\label{prop:exact-blocks}
Equality at a fixed interior rate implies \(Q_*^{\otimes k}\in\mathcal K_k\) for every \(k\), where \(Q_*\) is the optimal output law translated by the service floor. Equality of the optimized capacities gives the same conclusion at an optimizing full-feedback budget. Conversely, exact realization for every \(k\) at a fixed rate gives equality at that rate and hence equality of the optimized capacities if the rate maximizes full-feedback capacity.
\end{proposition}
\begin{proof}
If no-feedback capacity equals full-feedback capacity at \(\lambda\), \eqref{g:eq:2} and Fano's inequality imply divergence \(o(n)\) to \(Q_*^{\otimes n}\) for a sequence of reliable near-capacity codes. This is the queue version of the vanishing per-symbol output divergence for good memoryless-channel codes, studied by Shamai and Verd\'u \cite[Thm.~2]{ShamaiVerdu97} and, for nonvanishing error, by Polyanskiy and Verd\'u \cite{PolyanskiyVerdu14}. Here the queue bound \eqref{g:eq:2} supplies the divergence estimate. The average marginal law of disjoint length-\(k\) blocks has divergence at most \(D(P_{Y^n}\Vert Q_*^{\otimes n})/\lfloor n/k\rfloor\) by the chain rule and convexity. The average lies in \(\mathcal K_k\), since one can sample the block index before running the empty-start queue. Thus \(Q_*^{\otimes k}\in\mathcal K_k\) for every \(k\), by Pinsker's inequality and closedness. For the optimized comparison at \(m_*\), we first need a lower bound on the number of packets per unit time. Let \(R_\eta\) be the exponential law of rate \(\eta>0\) in continuous time or the geometric law of mass \((1-e^{-\eta})e^{-\eta j}\) on \(j\ge 0\) in slots. Write \(\ell_\eta\) for the constant term of its log density or log mass. Then
\[
D(K_w\Vert R_\eta)=-H(F)-\ell_\eta+\eta(w+\E S).
\]
Use the chain rule from Section~\ref{g:entropy} with \(R_\eta^{\otimes n}\), discard the nonnegative output divergence, and apply the time budget to get
\[
I(M;Y^n)\le \eta T+n L_\eta,
\qquad L_\eta=-H(F)-\ell_\eta.
\]
Along reliable codes with \(T\to\infty\) and \(\liminf (\log M)/T\ge r>0\), Fano gives \(\liminf I(M;Y^n)/T\ge r\). Choose \(\eta<r\) small enough that \(L_\eta>0\). Then \(\liminf n/T\ge (r-\eta)/L_\eta>0\). If the optimized capacities are equal, apply this bound to near-capacity codes with \(r=C_*>0\). Fano and \eqref{g:eq:3} give divergence \(o(T)\), hence \(o(n)\), and the same block extraction applies.

Conversely, suppose all optimal product blocks are realizable. Translate the normalized schedules back to the original time scale and draw each codeword independently from the realizing input law. The conditional output density or mass is a product of service densities or masses evaluated at the realized services, by the triangular queue recursion. Write \(f\) and \(q_*\) for the service and output densities or mass functions on the original time scale. The information density is \[
\sum_{i=1}^n \log f(S_i)-\sum_{i=1}^n\log q_*(Y_i).
\] Apply the law of large numbers to each sum. Their difference divided by the block length converges to \(c(m)\). The mean completion time of the ensemble is exactly \(n/\lambda\). The threshold bound \cite{Sh57} gives vanishing ensemble error. Select a deterministic codebook with vanishing error and mean time at most \(n(1/\lambda+\eta)\), using Markov's inequality with any fixed \(\eta>0\). Pad with a small fraction of extra packets to meet the exact time constraint. In continuous time the extra packets arrive with the last data packet. In slots they arrive in consecutive slots after the last data arrival, so each is ready by the previous departure because service is at least one slot. Each extra packet adds only its service time. For a prescribed total block length, choose a data fraction \(\alpha<1\) and \(\eta>0\) with \(\alpha(1/\lambda+\eta)+(1-\alpha)\mathbb ES<1/\lambda\). Letting \(\alpha\uparrow1\) proves equality.
\end{proof}

\paragraph{A gap bound.} The same argument bounds the size of the capacity gap. If \(Q_*^{\otimes k}\notin\mathcal K_k\), its total variation distance \(\Delta_k\) from that closed set is positive. Every disjoint block of a no-feedback code contributes at least \(2\Delta_k^2\) to the divergence in \eqref{g:eq:2}. The fixed-rate gap is therefore at least \(2\lambda\Delta_k^2/k\). At the optimized budget, apply \eqref{g:eq:3} for codes with \(n/T\) bounded away from zero and use the entropy bound for the remaining small rates.

\section{Recovering the arrival law}\label{g:inverse}

\begin{lemma}[Local convolution inversion]\label{lem:local-inverse}
Let \(F\) on \([0,\infty)\) have lower support endpoint zero. If a finite signed measure \(\sigma\) on \([0,\infty)\) satisfies \((\sigma*F)|_{[0,H)}=0\), then \(\sigma|_{[0,H)}=0\).
\end{lemma}
This is a local form of the Titchmarsh convolution theorem \cite{Titchmarsh}. Appendix~\ref{app:alternate} gives a direct reduction to that theorem.
\begin{proof}
Fix \(0<\delta<H\). For integer \(\ell\ge0\) write \(m_\ell=\int e^{-\ell x}\sigma(dx)\). Multiplication of Laplace transforms and \(F([0,\delta])>0\) give \[
|m_\ell|\le \frac{\|\sigma\|_{\rm TV}}{F([0,\delta])}e^{-\ell(H-\delta)}.
\] Now push \(\sigma\) forward by \(x\mapsto e^{-x}\) to a signed measure \(\tau\) on \([0,1]\). Its moments are \(m_\ell\). For \(|z|>1\), its Cauchy transform \(\int (z-u)^{-1}\tau(du)\) equals \(\sum_{\ell\ge0}m_\ell z^{-\ell-1}\). The bound extends the series analytically to \(|z|>e^{-(H-\delta)}\), where it agrees with the transform in the upper half plane by the identity theorem. The series is real on the real axis beyond \(e^{-(H-\delta)}\). The negative imaginary part of the transform at height \(\varepsilon\), divided by \(\pi\), is the convolution of \(\tau\) with the Poisson kernel. The analytic extension makes this imaginary part tend uniformly to zero on compact intervals to the right of \(e^{-(H-\delta)}\). The Poisson kernels form an approximate identity, so integration against any continuous test function supported there also converges to the integral against \(\tau\). Hence \(\sigma|_{[0,H-\delta)}=0\). Letting \(\delta\downarrow0\) proves the claim.
\end{proof}

\begin{proposition}[An output block determines its input law]\label{prop:queue-inverse}
In the normalized queue, a finite signed input measure whose departure measure vanishes on \(D_n<H\) vanishes on \(R_n<H\). In particular, the output law determines the input law.
\end{proposition}
\begin{proof}
For one packet use Lemma~\ref{lem:local-inverse}. For the induction, let \(B_n=\max(R_n,D_{n-1})\). Apply local convolution inversion in the last coordinate with any measurable event of \(D^{n-1}\) held fixed. This gives zero joint law of \((D^{n-1},B_n)\) on \(B_n<H\). For any \(x<H\), the restriction \(B_n\le x,D_{n-1}<x\) is the truncated prefix output of the input restricted to \(R_n\le x\). Induction recovers the restriction of this input's prefix marginal to \(R_{n-1}<x\), which is zero. Differences at two cutoffs \(u<v<H\), with prefix coordinates restricted to \(R_{n-1}<u\), give zero measure on \(u<R_n\le v\). A countable family of such rectangles covers and determines the off-diagonal restriction \(R_{n-1}<R_n<H\). The law on \(B_n<H\) also gives the truncated prefix output for \(R_n<H,D_{n-1}<H\). Induction at \(H\) recovers its prefix marginal. Subtract the off-diagonal marginal to recover the diagonal \(R_{n-1}=R_n<H\). This proves the induction. Letting \(H\) increase proves injectivity for the entire input law.
\end{proof}

In slots this inverse also follows from triangularity: departure vectors dominate arrival vectors coordinatewise, and each diagonal transition has probability \(F(\{0\})^n>0\) in normalized time.

\section{The invariant residual schedule}\label{g:residual}

\begin{lemma}[Regeneration of the residual schedule]\label{lem:residual-regeneration}
Suppose the normalized service is nondegenerate and the optimal product blocks of Proposition~\ref{prop:exact-blocks} can be realized. There is an infinite locally finite no-feedback schedule \(R\). After the first departure \(Y\), the remainder shifted by \(Y\) and clipped at zero has the original law and is independent of \(Y\). The first idle time has the optimizing law \(P_*\), with a zero atom of mass \(p\in(0,1)\) and unbounded support. The number of leading zero arrivals is geometric on the nonnegative integers and is independent of the positive arrival sequence.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:queue-inverse}, the input law of each shorter block is the prefix marginal of the input law of any longer block. Extend these laws to an ordered sequence \(R=(R_j)_{j\ge1}\) independent of an i.i.d. normalized service sequence. Its output gaps are i.i.d. with normalized law \(Q_*\). Since \(D_n\le R_n+\sum_{i=1}^n S_i\), the two laws of large numbers give \(\liminf R_n/n\ge m>0\). Thus only finitely many arrivals occur by any finite time.

After the first output \(Y=R_1+S_1\), the new schedule is \(R'=((R_{j+1}-Y)_+)_{j\ge1}\). The remaining services are independent of \(R',Y\). Conditional on any event of \(Y\) of positive probability, each future output block still has its exact product law. Injectivity therefore implies that \(R'\) has law \(R\) and is independent of \(Y\).

The law of \(W=R_1\) is \(P_*\) by one-dimensional convolution inversion. Also \(W'=R'_1=(X-S_1)_+\) with \(X=R_2-R_1\) independent of \(S_1\). Put \(p=\Pr(W=0)\). Since \(\mathbb EW=m>0\), \(p<1\). If \(p=0\), then \(X\ge b=\operatorname{ess\,sup} S_1\) almost surely. An infinite \(b\) would require an infinite interarrival gap. If \(0<b<\infty\), on the positive-probability event \(Y\le\epsilon<b/2\) one has \(W'\ge b-\epsilon\), contradicting its independence of \(Y\) and essential infimum zero. Thus \(p>0\) for nondegenerate service. If \(W\) had finite upper endpoint \(L>0\), then \(X\le L\) by the lower support endpoint zero of \(S_1\). On \(W'>L-\epsilon\) one would have \(S_1<\epsilon\) and \(Y\le L+\epsilon\), contradicting independence and the upper support endpoint \(L+b\) of \(Y\). Thus \(W\) is unbounded.

Condition on \(Y\le\epsilon\) and let \(\epsilon\downarrow0\). The conditional law of \(R\) tends in total variation to its law given \(R_1=0\), since \[
pF([0,\epsilon])\le \Pr(Y\le\epsilon)
\le \Pr(R_1\le\epsilon)F([0,\epsilon]).
\] Under this conditioning the shift by \(Y\) is at most \(\epsilon\), so each shifted coordinate converges to the corresponding unshifted coordinate. Since \(R'\) is independent of \(Y\), \(R\) has the law of the tail of \(R\) given \(R_1=0\). Iterating gives \(N\) leading zeros with \(\Pr(N=k)=(1-p)p^k\), independent of the positive point sequence \(G\) that follows them.
\end{proof}

\section{The weighted time-shift identity}\label{g:weight}

\begin{lemma}[Weighted shifts and the output tilt]\label{lem:output-tilt}
Under the hypotheses of Lemma~\ref{lem:residual-regeneration}, the optimal output has density or mass \(q(t)=p\,r(t)f(t)\), where \(f\) is the normalized service density or mass. The factor \(r\) is a positive exponential in time with positive exponent, or the powers of a constant greater than one in slots. Under the weighted shift \(T_t\) defined below, the law \(\Pi\) of the positive arrivals satisfies \(\Pi T_t=r(t)\Pi\).
\end{lemma}
\begin{proof}
Write \(\Pi\) for the law of the positive arrival sequence \(G\) from Lemma~\ref{lem:residual-regeneration}. Write \(M_t\) for its number of points in \((0,t]\), \(G_t\) for the remaining points shifted back by \(t\), and \(\xi_1\) for its first point. Count each packet when several arrive together. Let \(f,q\) be the normalized service and output density or mass functions. For a measurable set \(B\) of residual sequences, let \(a_j(t,B)\) record the event with \(j\ge0\) arrivals through \(t\). For \(j\ge1\), let \(b_j(t,B)\) weight the event by the density or mass for a first departure at \(t\) starting service at \(\xi_1\). Thus \[
a_j(t,B)=\Pr(M_t=j,G_t\in B),\qquad
b_j(t,B)=\mathbb E[f(t-\xi_1)\mathbf1_{\{M_t=j,G_t\in B\}}]\quad(j\ge1).
\]

If \(N>0\), \(Y=S_1\) and after the departure the number of zeros is \(N-1+M_Y\). If \(N=0\), \(Y=\xi_1+S_1\) and the new number is \(M_Y-1\). The new positive sequence is \(G_Y\) in both cases. To have \(k\) zeros at the cut when \(M_t=j\) and \(N>0\), the initial count must be \(k+1-j\), with probability \((1-p)p^{k+1-j}\). When \(N=0\), the corresponding term has \(M_t=k+1\). Divide the resulting joint law by the probability \((1-p)p^k\) for a new count of \(k\) zeros. Since the residual is independent of the departure time, this gives, for every \(k\ge0\), \begin{equation}\label{g:eq:4}
q(t)\Pi(B)
=p f(t)\sum_{j=0}^k p^{-j}a_j(t,B)+p^{-k}b_{k+1}(t,B).
\end{equation} In continuous time, choose one set of full Lebesgue measure for all \(k\) and a countable generating \(\pi\)-system of \(B\) containing the whole space. Equality extends to all \(B\) whenever the measures are finite.

Let \(T_t\) shift the point sequence by \(t\) with weight \(p^{-M_t}\). Shifting first by \(u\) and then by \(v\) has the same weight as shifting once by \(u+v\) because the counts on the two successive intervals add. At a time \(t\) where the identity holds and \(f(t)>0\), \eqref{g:eq:4} bounds \(\Pi T_t(\Omega)=\mathbb E p^{-M_t}\) by \(q(t)/(p f(t))\).

In continuous time, if \(\Pi T_L\) is finite then \[
\int_0^L p^{-k} b_{k+1}(t,B)\,dt
\le \mathbb E[p^{-k}\mathbf1_{\{M_L\ge k+1\}}]\longrightarrow0 .
\] The integral bound uses \(\int_{\xi_1}^L f(t-\xi_1)\,dt\le1\). Dominated convergence uses the integrable weight \(p^{-M_L}\). The remainder in \eqref{g:eq:4} is nonnegative and nonincreasing in \(k\), so it vanishes almost everywhere below \(L\). Choose \(L\) where the identity holds and \(f(L)>0\). Since the service floor is zero, the times below \(L\) with \(f(t)>0\) where the identity holds have positive measure. On this set \(\Pi T_t\) is a positive scalar multiple of \(\Pi\). For every sufficiently small \(v>0\) there are \(u,u+v\) in the set, by continuity of translations of the indicator in \(L^1\). Comparing \((\Pi T_u)T_v\) with \(\Pi T_{u+v}\) shows that \(\Pi T_v\) is also proportional to \(\Pi\). Iterating the shift extends the relation to every time. The factor \(r(t)=\mathbb E p^{-M_t}\) is finite, nondecreasing and multiplicative, hence \(r(t)=e^{\gamma t}\). The integrated remainder argument on every bounded interval now gives \begin{equation}\label{g:eq:5}
q(t)=p r(t) f(t) \quad\text{a.e.}
\end{equation} Normalization implies \(\gamma>0\), since \(p<1\).

In slots, a positive support time \(L\) exists for nondegenerate normalized service. Equation \eqref{g:eq:4} gives a finite \(\Pi T_L\). At \(L\) the remainder tends to zero by \(f\le1\) and integrability of \(p^{-M_L}\). Thus \(\Pi T_L\) is a scalar multiple of \(\Pi\), and iteration at multiples of \(L\) bounds \(\Pi T_t\) for every integer \(t\). Let \(k\to\infty\) in \eqref{g:eq:4} to get \eqref{g:eq:5} at every integer, including zeros of \(f\). By \eqref{g:eq:1}, \(q(t)>0\) for every integer \(t\ge0\) because the output from idle time \(t\) has positive mass at \(t\). Hence \(f(t)>0\) everywhere. Now \(\Pi T_t=r(t)\Pi\) at all integer times and \(r(t)=r(1)^t\), with \(r(1)>1\).
\end{proof}

\section{Monotonicity of the service law}\label{g:monotone}

\begin{lemma}[Monotone service density or mass]\label{lem:service-monotonicity}
Under the hypotheses of Lemma~\ref{lem:output-tilt}, the normalized service density has a nonincreasing representative in continuous time. In slots, the normalized service mass function is nonincreasing.
\end{lemma}
\begin{proof}
Use the weighted count identity for precisely one positive arrival before the cut. Comparing two nearby cut times will give a monotonicity bound on \(f\).

Let \(K_t^0\) be the unweighted shift restricted to \(M_t=0\), and \(B_t\) the shift restricted to \(M_t=1\) with weight \(f(t-\xi_1)\). Define the positive finite measure \(\Pi_t=r(t)\Pi-\Pi K_t^0\). It is the weighted shift restricted to \(M_t\ge1\). The case \(k=0\) of \eqref{g:eq:4} and \eqref{g:eq:5} gives \begin{equation}\label{g:eq:6}
p^{-1}\Pi B_t=f(t)\Pi_t,\qquad
\Pi_{t+\epsilon}=r(\epsilon)\Pi_t+\Pi_\epsilon K_t^0 .
\end{equation}

If there is exactly one point by \(t+\epsilon\), split at time \(\epsilon\) according to the location of the point. The contribution when it lies after \(\epsilon\) is \(\Pi K_\epsilon^0 B_t\). For the other contribution let \(\Gamma_\epsilon(dx,d\eta)\) record the sole point \(x\le\epsilon\) and the residual configuration \(\eta\) at time \(\epsilon\), on \(M_\epsilon=1\). Its residual marginal times \(p^{-1}\) is bounded by \(\Pi_\epsilon\). Adding the two contributions gives \[
\Pi B_{t+\epsilon}
=\Pi K_\epsilon^0 B_t+
  \int f(t+\epsilon-x)K_t^0(\eta,\cdot)\,\Gamma_\epsilon(dx,d\eta).
\] Substitute \(\Pi K_\epsilon^0=r(\epsilon)\Pi-\Pi_\epsilon\) and use \eqref{g:eq:6}. Subtract \(f(t+\epsilon)\Pi_\epsilon K_t^0\) from the two sides, discard the nonpositive contribution \(-p^{-1}\Pi_\epsilon B_t\), and use the bound on the residual marginal. Taking the mass of each side gives \begin{equation}\label{g:eq:7}
r(\epsilon)[f(t+\epsilon)-f(t)]\,\Pi_t(\Omega)
\le p^{-1}\int |f(t+\epsilon-x)-f(t+\epsilon)|\,d\Gamma_\epsilon.
\end{equation} For fixed \(\epsilon>0\) these relations hold for almost every \(t\) in continuous time. All terms are finite there, since the kernels used in the split are bounded in mass by the corresponding finite expressions in \eqref{g:eq:6}.

In continuous time \(\Pi_t(\Omega)\ge r(t)-1>0\) for \(t>0\). Also \[
\Gamma_\epsilon(\Omega)\le \Pr(M_\epsilon\ge1)
\le \frac{r(\epsilon)-1}{p^{-1}-1}=O(\epsilon).
\] Divide \eqref{g:eq:7} by \(r(\epsilon)\Pi_t(\Omega)\), integrate against a smooth nonnegative test function with compact support in \((0,\infty)\), and divide by \(\epsilon\). The right side tends to zero by translation continuity in \(L^1\) of \(f\) extended by zero. The distributional derivative of \(f\) is thus nonpositive, so \(f\) has a nonincreasing representative.

In slots take \(\epsilon=1\) in the one-point decomposition. Since \(x=1\) on \(M_1=1\), the bound on the residual marginal of \(\Gamma_1\) and \(\Pi K_1^0\le r(1)\Pi\) give
\[
\begin{aligned}
f(t+1)\Pi_{t+1}=p^{-1}\Pi B_{t+1}
&\le r(1)p^{-1}\Pi B_t+f(t)\Pi_1K_t^0\\
&=f(t)\Pi_{t+1}.
\end{aligned}
\]
Taking total masses and using \(\Pi_{t+1}(\Omega)\ge r(t+1)-1>0\) gives \(f(t+1)\le f(t)\) for every integer \(t\ge0\).
\end{proof}

\section{Entropy optimality and the service law}\label{g:contact}

\begin{proposition}[The normalized service law]\label{prop:normalized-service}
If a nondegenerate service law of finite entropy admits all the optimal product blocks of Proposition~\ref{prop:exact-blocks}, the normalized service law is exponential in continuous time and geometric on the nonnegative integers in slots.
\end{proposition}
\begin{proof}
The service law has unbounded support. Otherwise \eqref{g:eq:5} would give service and output the same upper support endpoint, but convolution with \(W\) of positive mean increases that endpoint. Thus the nonincreasing \(f\) is positive everywhere on the positive half line or integer grid, using its right-continuous version in continuous time. Every positive idle interval, or every positive idle value in slots, has positive probability. To see this, condition on a value of \(X=R_2-R_1\) above the desired idle interval or value. Since \(S_1\) is independent of \(X\) and has full support, \(W'=(X-S_1)_+\) has positive conditional probability of falling there. The event of a sufficiently large \(X\) has positive probability because \(W'\le X\) and \(W'\) is unbounded.

Write \(r(t)=e^{\gamma t}\) in both models, with \(\gamma=\log r(1)\) in slots. Since \(\log q(t)=\log p+\gamma t+\log f(t)\) by \eqref{g:eq:5}, the supporting bound \eqref{g:eq:1} gives an affine upper bound on \(J(w)=\mathbb E[-\log f(w+S)]\) with slope \(\beta-\gamma\), attained for \(P_*\)-almost every \(w\). It is finite at every \(w\) by \eqref{g:eq:1} and \eqref{g:eq:5}. In continuous time it is continuous on \([0,M]\) for each finite \(M\). Monotonicity provides the integrable bounds \(-\log f(S)\) and \(-\log f(M+S)\), and the countably many jumps of \(f\) have zero probability under \(S+w\). Since every positive interval has positive idle probability, continuity makes the affine identity hold everywhere. In slots it holds at every integer by full support and the atom at zero. In both models, \[
J(w)=H(F)+\kappa w,\qquad \kappa\ge0.
\]

For continuous time, the density has a finite boundary value. Indeed \[
\kappa w=\int f(s)\log\frac{f(s)}{f(s+w)}\,ds
\ge\int [f(s)-f(s+w)]\,ds=\int_0^w f(s)\,ds .
\] The inequality is \(\log u\ge1-1/u\). Therefore \(f(0+)\le\kappa<\infty\).

Put \(h(w)=-\log f(w)-\kappa w\). Monotonicity of \(-\log f\) gives \(h(w)\le H(F)\). To bound \(h\) below for \(w\ge1\), use \(\mathbb E h(w-1+S)=H(F)-\kappa\mathbb ES\). On \(S\le1\), \(h(w-1+S)\le h(w)+\kappa\), and the global upper bound applies on \(S>1\). Since \(F([0,1])>0\), this bounds \(h(w)\) below uniformly. On \([0,1]\) the boundary value and positivity of \(f\) bound \(h\).

The tail average \(\int f(s)h(w+s)\,ds\) is constant. Write \(\nu=-df\), the positive Stieltjes measure on \((0,\infty)\), of finite total mass \(f(0+)\). Layer integration writes this average as \[
\int \nu(dj)\int_0^j h(w+s)\,ds.
\] Right differentiation gives \(\int[h(w+j)-h(w)]\,\nu(dj)=0\). This uses right continuity of \(h\) and its uniform bound against the finite measure. Thus \(h\) is harmonic for the increment law \(\nu/f(0+)\). In slots the difference of successive tail averages gives the same statement for increment probabilities \((f(j-1)-f(j))/f(0)\), \(j\ge1\).

This is the half-line integrated Cauchy equation studied by Lau and Rao \cite{LauRao82}, related to the convolution equation of Choquet and Deny \cite{ChoquetDeny}. For the bounded function here, we use the martingale argument for such equations \cite{Raugi83,RaoShanbhag94}. For a bounded harmonic function and i.i.d. increments \(J_i\) of that law, \(h(w+\sum_{i=1}^n J_i)\) is a bounded martingale. Its successive differences tend to zero in \(L^2\). By Jensen and the iterated harmonic identity, \[
\int |h(w+j)-h(w)|^2\,P_J(dj)
\le
\mathbb E\left|h\left(w+\sum_{i=1}^{n+1}J_i\right)
             -h\left(w+\sum_{i=1}^{n}J_i\right)\right|^2
\longrightarrow0.
\] Intersect the full-measure sets of increments over rational \(w\ge0\), then use right continuity. In slots take the intersection over integer \(w\). Hence a full-measure set of increments consists of periods of \(h\). Positive differences and sums of periods are again periods on the half line, so all positive elements of the generated additive group are periods.

If the group is dense in \(\mathbb R\), arbitrarily small positive periods and right continuity make \(h\) constant. In slots the group \(\mathbb Z\) likewise gives constancy. These cases give an exponential density or geometric mass function. Otherwise the group is \(d\mathbb Z\), with \(d>0\) in continuous time and \(d>1\) an integer in slots. The derivative measure or mass differences are concentrated at multiples of \(d\). The period \(d\) of \(h\) makes \(f\) constant within each width-\(d\) block, with ratio \(e^{-\kappa d}\) from block to block. The service transform at frequency \(2\pi/d\) vanishes by the uniform factor inside a block. Its positive exponential tilt in \eqref{g:eq:5} has nonzero transform there. The within-block factor is an integral or sum of \(e^{(\gamma+2\pi i/d)x}\) over that block, which is nonzero because \(\gamma>0\). The block ratio after tilting is less than one by normalization. This contradicts \(Q_*=P_* * F\), whose transform must vanish wherever the service transform vanishes. Hence only the memoryless laws remain in normalized time.
\end{proof}

\section{Equality constructions}\label{g:equality}

\begin{proposition}[Achievability in the equality cases]\label{prop:equality-codes}
With shifted exponential or shifted geometric service, every optimal product output block can be realized without feedback. With deterministic service in slots, full feedback gives the same capacity as no feedback.
\end{proposition}
\begin{proof}
The equality cases for exponential and geometric service are classical \cite{AV,BA98}, with the relevant departure properties originating in \cite{Burke56,HB76}. We construct arrivals for an empty queue that give independent gaps with the required law. They also give the shifted cases through Section~\ref{g:blocks}.

For exponential service of rate \(v\), fix a target output rate \(0<a<v\). Let \(X_i\) be independent with law \(\Exp(a)\), let \(B_0\sim\Exp(v-a)\) be independent of them, and take all these variables independent of the service sequence. The ordered arrival schedule is
\[
A_i=(T_i-B_0)_+,\qquad T_i=\sum_{j=1}^i X_j.
\]
Define the auxiliary variables recursively together with candidate departure gaps by
\[
Y_i=S_i+(X_i-B_{i-1})_+,
\qquad B_i=S_i+(B_{i-1}-X_i)_+.
\]
For independent exponential clocks of rates \(a\) and \(v-a\), the minimum has law \(\Exp(v)\) and is independent of the signed difference. This follows by conditioning on which clock rings first and using the exponential residual law. The update replaces that minimum by the independent service \(S_i\), keeping the signed difference. This is the exponential product law for the local update \cite[Prop.~4.2(a)]{CS}. The update sends the product law \(\Exp(a)\otimes\Exp(v-a)\) to itself. Inductively, \(Y_1,\ldots,Y_i\) are independent with law \(\Exp(a)\) and are independent of \(B_i\).

To identify these gaps with the empty-start queue, let \(d_i=\max(A_i,d_{i-1})+S_i\) and \(T_0=d_0=0\). Since \(d_{i-1}\ge0\), adding \(B_0\) to \(\max(A_i,d_{i-1})\) gives \(\max(T_i,B_0+d_{i-1})\). Thus the induction hypothesis \(B_0+d_{i-1}=T_{i-1}+B_{i-1}\) gives
\[
B_0+d_i=T_{i-1}+\max(X_i,B_{i-1})+S_i=T_i+B_i.
\]
It also gives \(d_i-d_{i-1}=Y_i\). Thus a prefix of any length realizes independent exponential gaps, which maximize entropy at the prescribed mean.

We can also count the packets that arrive at time zero. Conditional on \(B_0=b\), the number of Poisson arrival epochs through \(b\) is Poisson with mean \(ab\), and the positive epochs after shifting by \(b\) form a fresh rate-\(a\) Poisson process independent of that count. Mixing over \(B_0\) gives \(\Pr(N=k)=(1-p)p^k\) with \(p=a/v\), independently of the positive process.

For normalized geometric service of success probability \(s\) on \(\{0,1,\ldots\}\), choose the geometric output with success probability \(a<s\) that has the prescribed mean. Set \(p=a/s\) and use \(\Pr(N=k)=(1-p)p^k\) for the leading zeros. At each positive integer time independently place a batch of size \(j\) with probability \((1-a)a^j\). Write \(B(z)=(1-a)/(1-az)\) and \(b_0=B(0)=1-a\). The positive residual configuration after \(t\) again has law \(\Pi\) independent of the counts and locations through \(t\). The generating function of the number of positive arrivals through time \(t\) is \(B(z)^t\), and \[
\sum_{k\ge0}z^k b_{k+1}(t,\Omega)
=a B(z)\sum_{x=1}^t b_0^{x-1} f(t-x) B(z)^{t-x}.
\] Indeed \((B(z)-b_0)/z=a B(z)\) accounts for the first nonempty batch after consuming its first packet. Since \[
(1-pz)s B(z)=b_0-(1-s)B(z),
\] the geometric sum telescopes and gives \[
(1-pz)\sum_{k\ge0} z^k b_{k+1}(t,\Omega)
=q(t)-p f(t)B(z)^t,
\] where \(f(t)=s(1-s)^t\) and \(q(t)=a(1-a)^t\). Comparing coefficients gives \eqref{g:eq:4}, with the factor \(\Pi(B)\) for any residual event. The coefficient identity gives the product law of the new leading-zero count, positive residual sequence and first departure. Iterating therefore gives independent entropy-maximizing output gaps. Proposition~\ref{prop:exact-blocks} turns these blocks into no-feedback codes. Restoring the service floor gives strictly increasing arrivals in the original slotted model. Deterministic slotted service gives equality because the encoder can compute every departure from the schedule and known service duration.
\end{proof}

\section{Infinite-capacity laws in continuous time}\label{g:infinite}

\begin{proposition}[Infinite capacity without feedback]\label{prop:infinite-capacity}
If the continuous service law has a nonzero singular component or a density of differential entropy \(-\infty\), the capacity without feedback is infinite at each interior rate.
\end{proposition}
\begin{proof}
Let \(U\) be independent uniform on \([0,1]\). The output \(U+S\) has a density bounded by one. If \(F\) has a singular component, its translates are not absolutely continuous with respect to this output law, so \(I(U;U+S)=\infty\). If \(F\) has a density \(f\) with \(H(F)=-\infty\), the infinite positive part of \(\int f\log f\) makes the same information infinite because the output density is bounded by one. Section~\ref{g:entropy} shows that a finite first moment controls the negative part of \(\int f\log f\). By finite quantization of mutual information \cite[Sec.~7.4]{Gray}, we can choose finite input and output labels whose mutual information is as large as we wish. Denote it by \(I_0\).

Fix a deterministic separation \(L>2\E S+1\) and send data packet \(i\) at \(iL+U_i\). These arrivals are ordered since \(0\le U_i\le1<L\). Use the symbol only when \(d_{i-1}\le iL\). This test is observable by the decoder and is determined before the current offset and service. At a usable position, the output relative to \(iL\) is \(U_i+S_i\).

Define \(B_i=(d_i-iL-1)_+\), with \(B_0=0\). Since \(U_i\le 1\), the FIFO recursion gives
\[
B_i\le (B_{i-1}-L)_+ + S_i
     = B_{i-1}-\min(B_{i-1},L)+S_i.
\]
At an unusable position \(d_{i-1}>iL\), so \(B_{i-1}>L-1\). Summing the recursion bound yields
\[
(L-1)\#\{i\le n:d_{i-1}>iL\} \le \sum_{i=1}^n S_i.
\]
The law of large numbers and the choice of \(L\) give at least \(n/2\) usable positions with probability tending to one, uniformly over all offset sequences.

Draw each word using independent uniform offsets, and keep the input label of each offset. Score a word by summing the log likelihood ratios of the finite additive channel over the usable positions. For the transmitted word the centered contributions are bounded martingale differences, since usability depends only on the past. The sum is at least \(n I_0/2-o(n)\) in probability. For a false word, conditional on the received labels and usable positions, the exponential of its sum has mean one. Markov's inequality and a union bound yield vanishing average error at any information rate below \(I_0/2\) nats per data packet. Choose a deterministic codebook with error at most the ensemble average.

The last arrival is at most \(nL+1\), so \(d_n\le nL+1+\sum_{i=1}^n S_i\) by the FIFO recursion. The mean time bound \(n(L+\E S)+1\) is uniform over codewords. For any interior output rate, use a fixed positive fraction \(\alpha<1\) of data packets and pad at the last data arrival. Choose \(\alpha\) small enough that
\[
\alpha(L+\E S)+(1-\alpha)\E S=\E S+\alpha L<1/\lambda.
\]
This satisfies the total budget for all sufficiently large block lengths. Since \(I_0\) can be arbitrarily large, the no-feedback capacity is infinite. Full feedback includes these codes.
\end{proof}

\section{Proof of the classification}\label{sec:classification-proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
For finite entropy, Proposition~\ref{prop:capacity-bound} identifies full-feedback capacity at each fixed rate and at the maximizing budget, with the converse valid for arbitrary time budgets. If the capacity without feedback equals that value, Proposition~\ref{prop:exact-blocks} gives exact product blocks at the comparison budget. For nondegenerate service, Proposition~\ref{prop:normalized-service} forces the law with its floor subtracted to be exponential in continuous time or geometric in slots. Restoring the floor gives the two shifted families.

Proposition~\ref{prop:equality-codes} and the converse direction of Proposition~\ref{prop:exact-blocks} give equality for the shifted families at every interior rate. Applying the same construction at a maximizing full-feedback rate gives equality under arbitrary expected time budgets. Deterministic slotted service also gives equality by Proposition~\ref{prop:equality-codes}. For every other finite-entropy law, the no-feedback capacity is bounded above by the full-feedback capacity by \eqref{s:eq:order}; equality was excluded above.

A continuous density of finite mean has either finite differential entropy or differential entropy \(-\infty\), as shown in Section~\ref{g:entropy}. Proposition~\ref{prop:infinite-capacity} covers the latter case and all laws with a singular component. Infinite no-feedback capacity at any interior rate implies infinite optimized no-feedback capacity, and both conclusions also hold with full feedback by \eqref{s:eq:order}.
\end{proof}

\clearpage
\appendix
\section{Conditional deficit and transform bounds}\label{sec:duality}
The converse in Section~\ref{g:entropy} can be made an equality by retaining the slack in the time budget and in the single-packet supporting inequality. The resulting identity leads to a conditional Laplace-transform bound on the departure divergence.

\subsection{An exact capacity-deficit identity}
Use the model of Section~\ref{s:sec:model}. Let \(Y_i\) be the \(i\)th interdeparture time and \(W_i\) its preceding idle time, so \(Y_i=W_i+S_i\). A deterministic encoder maps a message \(M\) to arrivals (possibly causally using feedback). Given \(M,Y^{i-1}\), the idle time is determined, and the current service is fresh and independent.

Fix \(m>0\), set \(\lambda=(m+\E S)^{-1}\), and define the full-feedback information per packet
\[
c(m)=\sup_{W\ge0,\ \E W\le m,\ W\perp S} I(W;W+S),
\qquad C^{\FF}(\lambda)=\lambda c(m).
\]
For each \(w\), let \(K_w\) be the probability law of \(w+S\). Lemma~\ref{lem:additive-optimizer} supplies the optimal output law and relative-entropy bound for service of finite entropy. The proposition records the identity whenever such a supporting bound is available.

\begin{proposition}[Deficit decomposition]\label{d:deficit-prop}
Suppose \(c(m)<\infty\) and there are a full-feedback optimal output law \(Q_*\) and \(\beta\ge0\) such that
\[
r(w):=c(m)+\beta(w-m)-D(K_w\Vert Q_*)\ge0
\quad\text{for all admissible }w.
\]
For a deterministic queue encoder with \(\sum_i\E W_i\le nm\), assuming the displayed relative entropies and expectations are finite,
\begin{align}
n c(m)-I(M;Y^n)
={}&\beta\left(nm-\sum_{i=1}^n\E W_i\right)
 +\sum_{i=1}^n\E r(W_i)\notag\\
&+D\left(P_{Y^n}\Vert Q_*^{\otimes n}\right).\label{d:deficit}
\end{align}
Every term on the right is nonnegative.
\end{proposition}
\begin{proof}
The conditional channel law is \(P_{Y_i|M,Y^{i-1}}=K_{W_i}\). The chain rule for relative entropy, followed by its decomposition with respect to the output marginal, gives
\[
\sum_i\E D(K_{W_i}\Vert Q_*)
=D(P_{M,Y^n}\Vert P_M\otimes Q_*^{\otimes n})
=I(M;Y^n)+D(P_{Y^n}\Vert Q_*^{\otimes n}).
\]
Substitute the definition of \(r\) and rearrange. The resulting identity separates the conditions needed for equality.
\end{proof}

The three terms are unused mean-time budget, failure to use dual-optimal idle times, and divergence of the departure law from the optimal product law. The last term separates further as
\[
D(P_{Y^n}\Vert Q_*^{\otimes n})
=\sum_i D(P_{Y_i}\Vert Q_*)
 +D\left(P_{Y^n}\Vert\bigotimes_i P_{Y_i}\right).
\]
Thus correct marginal laws can still lose capacity through dependence.

For reliable codes approaching \(C^{\FF}(\lambda)\), Fano's inequality and \eqref{d:deficit} show that all three terms vanish per packet. This is the output-divergence argument of Proposition~\ref{prop:exact-blocks}, with the slack terms made explicit. For its relation to empirical output statistics of good codes, see \cite{ShamaiVerdu97,PolyanskiyVerdu14}.

\subsection{A Laplace transform bound for idle-time dependence}
Let \(L_S(t)=\E e^{-tS}>0\) for \(t>0\). Let \(P_*\) be an optimal idle-time law generating \(Q_*=P_* * F_S\), and put \(L_*(t)=\int e^{-tw}P_*(dw)\). Nonnegativity of the variables makes these transforms well defined without density assumptions.

\begin{proposition}[Conditional Laplace witness]\label{d:laplace-prop}
For any nonanticipative queue encoder and any \(t>0\),
\begin{equation}
D(P_{Y^n}\Vert Q_*^{\otimes n})
\ge 2 L_S(t)^2\sum_{i=1}^n
\E\left[\left(\E[e^{-tW_i}\mid Y^{i-1}]-L_*(t)\right)^2\right].\label{d:laplace}
\end{equation}
Relative entropy is measured in nats. In particular, if the departures are exactly i.i.d. with law \(Q_*\), then \(W_i\) has law \(P_*\) and is independent of \(Y^{i-1}\) for every \(i\).
\end{proposition}
\begin{proof}
Independence of the current service gives
\[
\E[e^{-tY_i}\mid Y^{i-1}]
=L_S(t)\E[e^{-tW_i}\mid Y^{i-1}],
\qquad L_{Q_*}(t)=L_S(t)L_*(t).
\]
For any two probability measures \(P,Q\) and any function \(0\le\phi\le1\), Pinsker's inequality yields \(D(P\Vert Q)\ge2(\E_P\phi-\E_Q\phi)^2\). Apply it conditionally with \(\phi(y)=e^{-ty}\), integrate over histories, and sum using the relative-entropy chain rule. If the divergence is zero, conditional Laplace transforms agree with \(L_*\) on a countable dense set of positive \(t\); continuity and uniqueness of Laplace transforms give the final assertion.
\end{proof}

The bound uses the conditional expectation of the bounded test \(y\mapsto e^{-ty}\).

\section{Stationary limits of near-optimal queues}\label{sec:stationary}
We derive a stationary-limit theorem from vanishing output divergence and then a conditional consequence for capacity equality. The starting point is the departure divergence in Proposition~\ref{d:deficit-prop}.

\subsection{A backlog bound from departure statistics}
For an \(n\)-packet no-feedback input, let \(0\le a_1\le\cdots\le a_n\) be independent of the entire i.i.d. service sequence \(S_1,S_2,\ldots\), with service law \(F\) and \(0<\E S<\infty\). Set
\[
d_i=\max(a_i,d_{i-1})+S_i,\quad d_0=0,\quad
Y_i=d_i-d_{i-1},\quad T_i=d_i-a_i.
\]
Let \(N_i=\#\{j>i:a_j\le d_i\}\), the number of future indexed packets already present at departure \(i\). Packet order resolves ties. This definition is also valid when service times or interarrival gaps can be zero.

\begin{lemma}[Observable busy-block bound]\label{t:busy}
For any measurable set \(B\), any \(k\ge1\), and \(i+k\le n\),
\begin{equation}
\Pr(N_i\ge k)F(B)^k
\le\Pr\big((Y_{i+1},\ldots,Y_{i+k})\in B^k\big).\label{t:busyineq}
\end{equation}
\end{lemma}
\begin{proof}
On \(N_i\ge k\), packets \(i+1,\ldots,i+k\) have already arrived, so there is no idle time before any of these services: \(Y_{i+j}=S_{i+j}\). The event \(N_i\ge k\) is measurable with respect to all arrivals and services through index \(i\). By no-feedback exogeneity it is independent of the future service block. Intersecting that event with \((S_{i+1},\ldots,S_{i+k})\in B^k\) proves the bound.
\end{proof}

Fix a probability law \(Q\ne F\) on \([0,\infty)\). Choose \(B\) with
\[
p:=F(B)>Q(B)=:q,\qquad \rho:=q/p<1.
\]
Such a set exists for any distinct probability measures. Write
\[
D_n=D(P_{Y^n}\Vert Q^{\otimes n}),\qquad
\overline P_{n,k}=\frac1{n-k}\sum_{i=1}^{n-k}P_{Y_{i+1:i+k}}.
\]
Partition the sliding windows by their starting index modulo \(k\). Relative entropy to a product law is at least the sum of the relative entropies of disjoint block marginals. Convexity then gives
\[
D(\overline P_{n,k}\Vert Q^{\otimes k})\le\frac{kD_n}{n-k}.
\]
Averaging \eqref{t:busyineq} and applying Pinsker yields the finite-block estimate
\begin{equation}
\frac1{n-k}\sum_{i=1}^{n-k}\Pr(N_i\ge k)
\le \rho^k+\frac1{p^k}\sqrt{\frac{kD_n}{2(n-k)}}.\label{t:tail}
\end{equation}
The bound deteriorates for large \(k\), but \(k\) is kept fixed before taking \(n\to\infty\).

\begin{lemma}[Sojourn tightness]\label{t:tight}
Suppose \(D_n=o(n)\). For a packet index \(I_n\) uniform on \(\{1,\dots,n\}\) and independent of the queue variables,
\begin{equation}
\limsup_{n\to\infty}\Pr(T_{I_n}>t)
\le\rho^k+\frac{k\E S}{t},\qquad k\ge1,\quad t>0.\label{t:sojourn}
\end{equation}
Consequently the random sojourn times at a typical packet form a tight family.
\end{lemma}
\begin{proof}
For \(i>k\), either \(a_i\le d_{i-k}\), in which case \(N_{i-k}\ge k\), or \(a_i>d_{i-k}\). In the latter case at most the preceding \(k-1\) packets can remain ahead of packet \(i\) on its arrival, whence
\[
T_i\le S_{i-k+1}+\cdots+S_i.
\]
Average this union bound over \(i\), use \eqref{t:tail}, and apply Markov's inequality to the sum of \(k\) services. First choose \(k\) large enough to make \(\rho^k\) small, then choose \(t\) large enough.
\end{proof}

\subsection{The stationary limit}
\begin{theorem}\label{t:stationary}
Let \(F\) have positive finite mean. Let \(Q\ne F\) have finite mean strictly greater than \(\E S\). Suppose there is a sequence of initially empty no-feedback FIFO input laws, independent of the i.i.d. services, such that
\[
\sup_n\frac{\E d_n}{n}<\infty,
\qquad D(P_{Y^n}\Vert Q^{\otimes n})=o(n).
\]
Then there is a stationary two-sided process \((A_i,S_i,T_i,Y_i)_{i\in\mathbb Z}\) with finite coordinates satisfying:
\begin{enumerate}
\item \((S_i)\) is i.i.d. with law \(F\), independent of the entire interarrival process \((A_i)\);
\item the queue is nonanticipative: future services are independent of all arrivals and the preceding queue state/history;
\item \(T_i=S_i+(T_{i-1}-A_i)_+\) and \(Y_i=S_i+(A_i-T_{i-1})_+\);
\item \((Y_i)\) is i.i.d. with law \(Q\), and \(\E A_i=\E_QY>\E S\).
\end{enumerate}

\end{theorem}
\begin{proof}
Put \(A_1=a_1\) and \(A_i=a_i-a_{i-1}\) for \(i\ge2\). Center all coordinate sequences at an independent uniform packet index. For every fixed window length, the averaged output-window law tends to \(Q^{\otimes k}\) in total variation by the bound preceding \eqref{t:tail}.

The typical \(A_i\) are tight because \(\sum_i\E A_i=\E a_n\le\E d_n=O(n)\). Typical \(S_i\) have the fixed law \(F\); typical \(Y_i\) are tight by the output-window convergence; typical \(T_i\) are tight by Lemma~\ref{t:tight}. The same bounds hold for any fixed shift of the centering index, with vanishing boundary corrections. A diagonal subsequence therefore gives a joint weak limit on the countable product of the coordinate spaces.

Shifting the centering index by one changes these averaged laws in total variation by at most \(2/n\) (pad outside the finite block arbitrarily). Hence the limit is stationary. Away from the boundary, the displayed queue recursions hold and involve continuous max/addition functions, so they pass to the limit.

For any fixed finite sets of relative indices, the arrival coordinates are independent of the service coordinates before taking the limit. Although the random index mixes arrival laws, the service-window law is the same i.i.d. law for every interior index, so independence is retained. This factorization passes to the limit and, by cylinder sets, proves independence of the entire two-sided arrival and service processes. The analogous argument with preceding states and future services preserves nonanticipation. The finite output-window limits give the i.i.d. output process.

Fatou gives \(\E A_0<\infty\). The recursions imply
\[
T_i-T_{i-1}=Y_i-A_i,
\]
whose right side is integrable. Stationarity implies the expectation of this difference is zero, even if \(\E T_i=\infty\): apply stationarity to \(T_i\wedge K\), then dominated convergence, using
\[
|(T_i\wedge K)-(T_{i-1}\wedge K)|\le|T_i-T_{i-1}|.
\]
Thus \(\E A_i=\E Y_i=\E_QY>\E S\).
\end{proof}

\begin{corollary}[Capacity equality implies stationary realizability]\label{t:capacity}
Let \(m>0\), \(\lambda=(m+\E S)^{-1}\), and let \(c(m)=C^{\FF}(\lambda)/\lambda<\infty\). Assume a full-feedback optimizer with output \(Q_*\) of mean \(m+\E S\) and a dual certificate
\[
r(w)=c(m)+\beta(w-m)-D(\mathcal L(w+S)\Vert Q_*)\ge0,
\qquad\beta\ge0,
\]
with the finiteness needed for Proposition~\ref{d:deficit-prop}. That identity states
\[
n c(m)-I(M;Y^n)
=\beta\left(nm-\sum_i\E W_i\right)
 +\sum_i\E r(W_i)+D(P_{Y^n}\Vert Q_*^{\otimes n}).
\]
If no-feedback capacity equals full-feedback capacity, there exists a stationary causal no-feedback realization of \(Q_*^{\otimes\mathbb Z}\) with the properties of Theorem~\ref{t:stationary}. Consequently, absence of such a realization implies a strict fixed-rate feedback gain.
\end{corollary}
\begin{proof}
Reliable codes approaching the common capacity and Fano's inequality force the last term in the deficit identity to be \(o(n)\). Theorem~\ref{t:stationary} applies. In the resulting stationary queue, convolution and uniqueness of Laplace transforms identify the marginal idle law with the optimizing idle law; it is also independent of previous departures, by Proposition~\ref{d:laplace-prop}.
\end{proof}

The finite-block distance in Section~\ref{g:blocks} also gives a bound on the size of the capacity gap.

\subsection{From the stationary queue to an invariant residual schedule}
\label{app:stationary-bridge}

Under equality, use the supporting bound of Lemma~\ref{lem:additive-optimizer}. After normalizing arrivals to have gaps at least the service floor, as in Section~\ref{g:blocks}, apply Theorem~\ref{t:stationary}. Subtract the service floor from the stationary interarrival, service, sojourn, and interdeparture coordinates. The queue recursions remain valid in these coordinates. After departure \(i\) the clipped future arrival schedule is
\[
R_j=\left(\sum_{\ell=1}^j A_{i+\ell}-T_i\right)_+,\qquad j\ge1.
\]
It is independent of the future services by nonanticipation and arrival exogeneity. To see that only finitely many arrivals occur in each bounded interval, use the sojourn identity
\[
\sum_{\ell=1}^j A_{i+\ell}
=\sum_{\ell=1}^j Y_{i+\ell}+T_i-T_{i+j}.
\]
The first sum on the right divided by \(j\) tends to the positive output mean. Stationarity of the finite \(T\) coordinates makes \(T_{i+j}/j\) tend to zero in probability. The nondecreasing arrival sums must therefore diverge almost surely.

The next relative schedule is \(R'_j=(R_{j+1}-Y_{i+1})_+\). Given any event of \(Y_{i+1}\) of positive probability, its future output blocks have their independent product laws. By Section~\ref{g:inverse}, its conditional law equals the unconditional law of \(R\) from stationarity. Thus \(R'\) has law \(R\) independently of \(Y_{i+1}\). The endpoint, count, and rigidity arguments of Sections~\ref{g:residual}--\ref{g:contact} apply.

\section{Dependence of interarrival and sojourn times}\label{sec:counterexample}
We start with a stationary shifted-geometric queue whose arrivals and services are independent. The geometric departure law is the one discussed in Appendix~\ref{sec:shifts} and in the local product-law calculation of Croydon and Sasada \cite{CS}. A change to the arrival schedule preserves those departures and introduces dependence between an interarrival gap and the preceding sojourn.

\subsection{Dependent inputs to the local update}
\begin{proposition}[Optimal independent departures with dependent raw inputs]\label{t:raw-counterexample}
There is a stationary causal no-feedback queue with strictly increasing integer arrivals, nonmemoryless shifted-geometric service, and feedback-optimal i.i.d. departures, for which the next interarrival gap and current sojourn time are dependent. For the construction with parameters \(0<q<p<1\), their covariance is \(q/(2p)>0\).
\end{proposition}
\begin{proof}
Write \(G_u\sim\operatorname{Geom}_+(u)\), with \(\Pr(G_u=j)=u(1-u)^{j-1}\) for \(j\ge1\). Choose \(0<q<p<1\) and an integer \(c\ge2\). Start from the stationary queue with independent renewal arrivals and services
\[
A_i=c-1+G_q,\qquad S_i=c-1+G_p.
\]
The geometric Burke/product-map construction gives
\[
T_i\sim c-1+G_r,\qquad r=\frac{p-q}{1-q},
\]
and i.i.d. departures \(Y_i\sim c-1+G_q\). These are the geometric invariant laws with a common shift in Croydon--Sasada \cite[Prop.~4.2(b)]{CS}. They also follow by applying the deterministic service-shift transformation to the geometric queue. Since \(Y_i\ge c\) and its mean is \(c-1+1/q\), this shifted geometric output maximizes entropy under that support/mean constraint and attains the feedback output optimum. The service is nonmemoryless for \(c\ge2\).

Let \(U\) be an independent uniform parity bit. Advance selected arrivals by one time unit:
\[
\delta_i=\mathbf1_{\{i+U\ \mathrm{even}\}}\mathbf1_{\{A_i=c\}},
\qquad a'_i=a_i-\delta_i.
\]
Selected indices are never adjacent. If \(\delta_i=1\), its predecessor is unchanged, and
\[
a_i=a_{i-1}+c\le d_{i-1},
\]
because service times are at least \(c\). Both the original and advanced arrival are therefore already present before the same service start. The original departures satisfy the modified recursion at every index. The altered arrival gaps satisfy
\[
A'_i=A_i+\delta_{i-1}-\delta_i\ge c-1\ge1.
\]
They remain strictly increasing valid slotted inputs, independent of the service process. Uniform parity makes the construction stationary in packet index. Its sojourn times are \(T'_i=T_i+\delta_i\), and its output process and idle times are unchanged.

Nevertheless, the new arrival and state variables are dependent:
\begin{equation}
\operatorname{Cov}(A'_{i+1},T'_i)=\frac{q}{2p}>0.\label{t:cov}
\end{equation}
To check this, original renewal arrivals give \(A_{i+1}\perp(T_i,\delta_i)\), while \(\delta_{i+1}\perp T_i\). Also
\[
\E\delta_i=q/2,\quad \delta_i\delta_{i+1}=0,\quad
\operatorname{Cov}(\delta_i,T_i)=\frac q2\left(\frac1p-1\right).
\]
The last equality follows from
\(\E[T_i\mid A_i=c]-\E T_i=1/p-1\) and the queue recursion. Expanding the covariance of \(A_{i+1}+\delta_i-\delta_{i+1}\) and \(T_i+\delta_i\) yields \eqref{t:cov}.

The departure law alone therefore does not put \((S_{i+1},A_{i+1},T_i)\) in the class of independent local inputs studied in \cite{CS}. The following normalization recovers the original schedule in this example.
\end{proof}

\subsection{Departure-preserving normalization}
\begin{lemma}[Departure-preserving normalization]\label{t:normalization}
If \(S_i\ge c\ge0\), a finite no-feedback schedule can be normalized by
\[
\widehat a_1=a_1,\qquad
\widehat a_i=\max(a_i,\widehat a_{i-1}+c),\quad i\ge2.
\]
This transformation preserves every departure and uses only the arrival schedule.
\end{lemma}
\begin{proof}
By induction \(\widehat a_{i-1}+c\le d_{i-1}\), so taking the maximum with \(d_{i-1}\) produces the original start. It uses only the original arrival schedule, preserving independence from service. For the counterexample, the two-sided envelope \(\sup_{j\le i}(a'_j+(i-j)c)\) equals \(a_i\). All terms are at most \(a_i\) by the original gap bound. The term \(j=i\) attains \(a_i\) when \(\delta_i=0\), and \(j=i-1\) attains it when \(\delta_i=1\).
\end{proof}

\textbf{A strengthened necessary condition.} Normalize every finite code before applying Theorem~\ref{t:stationary}. Departure laws and completion-time costs are unchanged, and \(\widehat a_n\le d_n\) retains the tightness bound. Since \(\widehat A_i\ge c\) for every interior packet, the closed inequality passes to the stationary limit. Thus capacity equality forces the existence of a stationary realization with \(A_i\ge c\). This condition applies to arbitrary exogenous arrivals. Failure of even this normalized stationary realizability is sufficient for a strict gap under the same duality hypotheses.

\section{Alternative analytic proofs}\label{app:alternate}

\subsection{Local signed convolution by support addition}

The local inversion statement in Section~\ref{g:inverse} also follows from the compact-support form of the Titchmarsh convolution theorem \cite{Titchmarsh}. For a cutoff \(H>0\), restrict the signed input measure and the service law to \([0,H]\). Their convolution is unchanged on \([0,H)\). Convolve each restricted measure with \(\mathbf1_{[0,H+1]}\) to obtain compactly supported integrable functions. Below \(H\) these functions are the cumulative masses of the measures. The service function has left support endpoint zero. A nonzero signed input below \(H\) would make its cumulative mass nonzero below \(H\) by right continuity. The convolution of the two functions vanishes below \(H\) because the convolution of the restricted measures does. Titchmarsh support addition gives a contradiction. The induction in Section~\ref{g:inverse} then gives schedule inversion.

\subsection{The harmonic argument when the density is unbounded at zero}
\label{app:jump-harmonic}

Here is a second proof of the continuous harmonic step. Assume a positive nonincreasing density \(f\) and the affine entropy condition
\[
J(w)=\E[-\log f(w+S)]=H(F)+\kappa w
\]
from Section~\ref{g:contact}. The function \(h(w)=-\log f(w)-\kappa w\) is bounded on \([\delta,\infty)\) for every \(\delta>0\) by the tail-average argument there. Its \(f\)-weighted tail average is constant. In this proof we allow an infinite limit \(f(0+)\).

Put \(\nu=-df\) on \((0,\infty)\), so \(\int j\,\nu(dj)=1\). Smooth \(h\) using a smooth unit-mass kernel supported on small positive shifts, obtaining \(h_\eta\). This is bounded and Lipschitz on \([\delta,\infty)\), and its \(f\)-weighted tail average is constant by Fubini. Writing that average as \(\int\nu(dj)\int_0^j h_\eta(w+s)\,ds\) and differentiating gives
\[
\int \bigl(h_\eta(w+j)-h_\eta(w)\bigr)\nu(dj)=0.
\]
Differentiation is justified by the Lipschitz bound times \(j\), which is integrable.

Truncate \(\nu\) to \([1/n,\infty)\) and let \(Z^{(n)}\) be its compound Poisson jump process. The truncated generator on \(h_\eta\) has absolute value at most
\(\mathrm{Lip}(h_\eta)\int_{(0,1/n)} j\,\nu(dj)\), uniformly on \([\delta,\infty)\). Differentiation of the finite-rate Poisson expectation therefore bounds
\(\big|\E h_\eta(w+Z^{(n)}_1)-h_\eta(w)\big|\) by the same quantity. Couple the jumps of the truncations by independent Poisson processes on disjoint jump-size intervals. The sums increase to a finite random variable \(Z_1\) since their expected total jump length is at most one. Bounded convergence makes \(h_\eta\) harmonic for the law of \(Z_1\).

The bounded-martingale period argument in Section~\ref{g:contact} gives every support increment of \(Z_1\) as a period of the continuous \(h_\eta\). Each positive support point \(j\) of \(\nu\) is a difference of two support points of \(Z_1\). To see this, split off a finite-rate part containing a neighborhood of \(j\), and use its zero-jump and one-jump possibilities with the same support point of the independent remainder. Thus \(j\) is a period. Let the smoothing width tend to zero using the right-continuous \(f\), and then let \(\delta\downarrow0\). The resulting period group gives either a constant \(h\) or a width-\(d\) staircase density. The latter is excluded by the transform argument in Section~\ref{g:contact}.

\section{Operational service shifts and equality formulas}\label{sec:shifts}
Adding a fixed time to each service changes the rate by a simple rescaling. We prove the correspondence between codes in both directions for all three feedback models. The resulting formulas follow by shifting the equality constructions in Section~\ref{g:equality}. Related index-dependent shifts occur in zero-error timing channels \cite[Sec.~V-A]{KST17}.

\subsection{Code transformation under a service shift}

\begin{lemma}[Pathwise time change]\label{s:lem:time}
Let \(s_0\ge0\), let \((\tilde a_k)_{k\ge1}\) be real with \(\tilde a_1\ge0\), and let \((\sigma_k)_{k\ge1}\subset[0,\infty)\). Define \((\tilde b_k,\tilde d_k)\) by \(\tilde d_0=0\), \(\tilde b_k=\max(\tilde a_k,\tilde d_{k-1})\), \(\tilde d_k=\tilde b_k+\sigma_k\). Let \(a_k=\tilde a_k+(k-1)s_0\), and let \((b_k,d_k)\) be given by \(d_0=0\), \(b_k=\max(a_k,d_{k-1})\), \(d_k=b_k+s_0+\sigma_k\). Then for all \(k\ge1\)
\begin{equation}\label{s:eq:time}
b_k=\tilde b_k+(k-1)s_0,\qquad d_k=\tilde d_k+k s_0 .
\end{equation}
Moreover, let \(\tilde a^{\uparrow}_k=\max(\tilde a_1,\dots,\tilde a_k)\). The recursion driven by \(\tilde a^{\uparrow}\) yields the same \((\tilde b_k,\tilde d_k)\) as the recursion driven by \(\tilde a\), and \(\tilde a^{\uparrow}_k\le\tilde d_k\) for all \(k\).
\end{lemma}

\begin{proof}
Suppose \(d_{k-1}=\tilde d_{k-1}+(k-1)s_0\); this holds for \(k=1\). Since \(\max(x+c,y+c)=\max(x,y)+c\),
\[
b_k=\max\big(\tilde a_k+(k-1)s_0,\ \tilde d_{k-1}+(k-1)s_0\big)=\tilde b_k+(k-1)s_0,
\]
and then \(d_k=b_k+s_0+\sigma_k=\tilde d_k+ks_0\). For the second claim, suppose the two recursions agree up to index \(k-1\) with common departure time \(D=\tilde d_{k-1}\ge\tilde a^{\uparrow}_{k-1}\); for \(k=1\) both use \(\tilde a_1=\tilde a^\uparrow_1\). Then \(\max(\tilde a_k,D)=\max(\max(\tilde a_k,\tilde a^{\uparrow}_{k-1}),D)=\max(\tilde a^\uparrow_k,D)\), so the start and departure times agree at index \(k\), and \(\tilde d_k\ge\max(\tilde a^{\uparrow}_k,D)\ge\tilde a^\uparrow_k\) because \(\sigma_k\ge0\).
\end{proof}

\begin{theorem}[Shift equivariance]\label{s:thm:shift}
Let \(F_0\) be a law on \([0,\infty)\) with mean \(0<1/\mu_0<\infty\), let \(s_0\ge0\), and let \(F\) be the law of \(s_0+S_0\) with \(S_0\sim F_0\), so that \(1/\mu=s_0+1/\mu_0\). For \(\mathsf X\in\{\N,\WF,\FF\}\) and every \(\lambda\in(0,\mu)\),
\begin{equation}\label{s:eq:equiv}
C^{\mathsf X}_F(\lambda)=(1-\lambda s_0)\,C^{\mathsf X}_{F_0}(\lt),\qquad \lt=\frac{\lambda}{1-\lambda s_0}\in(0,\mu_0).
\end{equation}
\end{theorem}

\begin{proof}
First, \(\lambda<\mu\) is equivalent to \(\lambda(1+s_0\mu_0)<\mu_0\), which gives \(1-\lambda s_0>0\) and \(\lt<\mu_0\). Couple the two queues through \(S_k=s_0+S_{0,k}\).

(\(\ge\)) Take an \((n,M,n/\lt,\varepsilon)\) code of type \(\mathsf X\) for \(F_0\), with encoders \(\tilde f_k\) and decoder \(\tilde\phi\). Define a code for \(F\) by \(a_k=\tilde a_k+(k-1)s_0\), where \(\tilde a_k\) is the output of \(\tilde f_k\) evaluated on the translated feedback. For type \(\FF\) the translated feedback is \((d_j-js_0)_{j<k}\); for type \(\WF\) it is \((b_j-(j-1)s_0)_{j<k}\). The decoder is \(\phi(d_1,\dots,d_n)=\tilde\phi\big((d_k-ks_0)_{k\le n}\big)\). The new codewords are nondecreasing, because \(a_k-a_{k-1}=\tilde a_k-\tilde a_{k-1}+s_0\ge0\). By Lemma~\ref{s:lem:time} and induction on \(k\), for every message and every realization of the service times, the translated feedback and the translated departures coincide with the feedback and departures of the original code in the \(F_0\)-queue. Hence the error event is unchanged, and \(\E[d_n]=\E[\tilde d_n]+ns_0\le n/\lt+ns_0=n/\lambda\). The rate is \(\lambda\log M/n=(1-\lambda s_0)\cdot\lt\log M/n\).

(\(\le\)) Take an \((n,M,n/\lambda,\varepsilon)\) code of type \(\mathsf X\) for \(F\). Define a code for \(F_0\) whose encoder emits \(\tilde a^\uparrow_k=\max_{j\le k}\tilde a_j\), where \(\tilde a_j=a_j-(j-1)s_0\) and \(a_j\) is the output of \(f_j\) evaluated on the back-translated feedback: \((\tilde d_i+is_0)_{i<j}\) for type FF, and \((\tilde b_i+(i-1)s_0)_{i<j}\) for type WF. Its decoder applies \(\phi\) to \((\tilde d_k+ks_0)_k\). The running maximum is computable from the encoder's own past outputs and is nondecreasing with \(\tilde a^\uparrow_1=a_1\ge0\). By Lemma~\ref{s:lem:time} (both parts) and induction on \(k\), the \(F_0\)-queue driven by \(\tilde a^\uparrow\) produces exactly \(\tilde b_k=b_k-(k-1)s_0\) and \(\tilde d_k=d_k-ks_0\). Hence the error event is unchanged and \(\E[\tilde d_n]=\E[d_n]-ns_0\le n/\lt\). The rate is \(\lt\log M/n=(1-\lambda s_0)^{-1}\cdot\lambda\log M/n\).

Both transformations preserve the type of the code and its error probability, and rescale the rate by the factor \(1-\lambda s_0\) or its inverse. The new encoders and decoders are measurable, being compositions of the original ones with translations and maxima. Applying the transformations to sequences of codes with vanishing error probability proves \eqref{s:eq:equiv}.
\end{proof}

\begin{corollary}\label{s:cor:invariance}
For every \(\lambda\in(0,\mu)\), \(C^{\FF}_F(\lambda)>C^{\N}_F(\lambda)\) if and only if \(C^{\FF}_{F_0}(\lt)>C^{\N}_{F_0}(\lt)\), and likewise with \(\WF\) in place of \(\FF\). Since \(\lambda\mapsto\lt\) maps \((0,\mu)\) onto \((0,\mu_0)\), the class of service laws for which feedback increases capacity at every output rate, or at some output rate, is invariant under shifts.
\end{corollary}

For optimized capacities, the two curves are reweighted before maximization. By \eqref{s:eq:equiv} and \(1-\lambda s_0=1/(1+s_0\lt)\), we have \(\sup_\lambda C^{\mathsf X}_F(\lambda)=\sup_{\lt}C^{\mathsf X}_{F_0}(\lt)/(1+s_0\lt)\).

\begin{remark}\label{s:rem:ff}
For \(\mathsf X=\FF\), \eqref{s:eq:equiv} can also be read off from the single-letter formula \cite{AV,ST}
\[
C^{\FF}_F(\lambda)=\lambda\sup\big\{I(W;W+S):\ W\ge0\text{ independent of }S,\ \E[W]\le1/\lambda-1/\mu\big\}.
\]
Indeed, \(I(W;W+s_0+S_0)=I(W;W+S_0)\) and \(1/\lambda-1/\mu=1/\lt-1/\mu_0\). For \(\mathsf X\in\{\N,\WF\}\) no such formula is known in general, and the pathwise argument is needed; it is the running maximum in Lemma~\ref{s:lem:time} that makes the direction (\(\le\)) work.
\end{remark}

\subsection{A finite-code consequence of the converse}

For a law \(F\) with a density and finite differential entropy \(H(F)\), let
\[
\varphi_F(m)=\sup\big\{H(W+S):\ W\ge0,\ W\text{ independent of }S\sim F,\ \E[W]\le m\big\},\qquad m\ge0 .
\]
\begin{proposition}\label{s:prop:conv}
Let \(F\) have a density, finite mean \(1/\mu\) and finite differential entropy. Every \((n,M,T,\varepsilon)\) code of type \(\FF\) satisfies \(T\ge n/\mu\) and
\begin{equation}\label{s:eq:fano}
(1-\varepsilon)\log M\le n\big[\varphi_F(T/n-1/\mu)-H(F)\big]+\log 2 .
\end{equation}
Consequently \(C^{\FF}_F(\lambda)\le\lambda[\varphi_F(1/\lambda-1/\mu)-H(F)]\) for \(0<\lambda<\mu\), and
\(C^{\FF}_F\le\sup_{0<\lambda\le\mu}\lambda[\varphi_F(1/\lambda-1/\mu)-H(F)]\).
\end{proposition}

\begin{proof}
Let \(U\) be the message. The recursion gives \(T\ge n/\mu\). Apply \eqref{g:eq:2} at \(m=T/n-1/\mu>0\) and drop the nonnegative departure divergence. This gives \(I(U;Y^n)\le n[\varphi_F(m)-H(F)]\). If \(m=0\), all the idle times vanish, so the gaps are the service times and carry no message information. Now apply Fano's inequality. For arbitrary expected time budgets divide by \(T\) and take the supremum of the resulting bound over \(n/T\in(0,\mu]\).
\end{proof}

\subsection{Memoryless queues}\label{s:sec:ach}

For the stationary slotted queue, we record the discrete Burke property with the slot convention of Section~\ref{s:sec:model}. The discrete result goes back to Hsu and Burke \cite{HB76}; see also Prabhakar and Gallager \cite{PG03}.

\begin{lemma}[Discrete Burke property]\label{s:lem:burke}
In the discrete-time model, let a packet arrive at each instant independently with probability \(r\), let the service times be i.i.d.\ \(\Geom(p)\) with \(0<r<p<1\), and run the queue in its stationary regime. Then the departure indicators are i.i.d.\ Bernoulli\((r)\), and the probability that the system is empty at an instant, after departures and before arrivals, equals \((p-r)/(p(1-r))\).
\end{lemma}

\begin{proof}
Let \(X_t\) be the number of packets in the system at instant \(t\), after departures and before arrivals, let \(\alpha_t\in\{0,1\}\) indicate an arrival at instant \(t\), and let \(\delta_{t+1}\in\{0,1\}\) indicate a departure at instant \(t+1\). A packet in service during the slot \([t,t+1)\) completes at \(t+1\) with probability \(p\), independently of the past, so \((X_t)\) is a Markov chain whose transition \(x\to y\) carries the label \((\alpha_t,\delta_{t+1})\). For \(x\ge1\), the labels \((0,0)\), \((0,1)\), \((1,0)\), \((1,1)\) occur with probabilities \((1-r)(1-p)\), \((1-r)p\), \(r(1-p)\), \(rp\) and lead to \(y=x\), \(x-1\), \(x+1\), \(x\). For \(x=0\), the label \((0,1)\) is impossible, \((0,0)\) has probability \(1-r\), and \((1,0)\), \((1,1)\) are as before. With \(\rho=r(1-p)/((1-r)p)\in(0,1)\), the law \(\pi_x=(1-\rho)\rho^x\) satisfies
\[
\pi_x\Pr(x\to y\text{ with label }(a,e))=\pi_y\Pr(y\to x\text{ with label }(e,a))
\]
for all \(x,y\ge0\) and \(a,e\in\{0,1\}\): for the labels \((1,0)\) and \((0,1)\) this is \(\pi_x r(1-p)=\pi_{x+1}(1-r)p\), and the other cases are immediate. Summing over \(x\) and the labels shows that \(\pi\) is stationary, and the identity shows that the stationary chain run backwards in time, with the two labels exchanged, has the same law as the chain run forwards. In the forward chain the arrival labels are i.i.d.\ Bernoulli\((r)\); therefore so are the departure labels. Finally, \(\pi_0=1-\rho=(p-r)/(p(1-r))\).
\end{proof}

\begin{proposition}[Memoryless-server capacity lower bounds]\label{s:prop:ach}
(a) For \(F_0=\Exp(\nu)\) and every \(\lt\in(0,\nu)\), \(C^{\N}_{F_0}(\lt)\ge\lt\log(\nu/\lt)\).

(b) In the discrete-time model, for \(F_0=\Geom(p)\) with \(0<p<1\) and every \(\lt\in(0,p)\), \(C^{\N}_{F_0}(\lt)\ge\Hb(\lt)-(\lt/p)\Hb(p)\).
\end{proposition}

\begin{proof}
The exponential-server formula is due to Anantharam and Verd\'u \cite{AV}, and the geometric-server formula is due to Bedekar and Azizoglu \cite{BA98}. In the conventions of this paper, Proposition~\ref{prop:equality-codes} gives independent optimal departure gaps from an empty queue, and Proposition~\ref{prop:exact-blocks} turns them into codes at the given rate. In case (a) the difference between the exponential output and service entropies is \(\log(\nu/\lt)\). In case (b) the corresponding geometric entropy difference is \(\Hb(\lt)/\lt-\Hb(p)/p\). Multiplication by \(\lt\) gives the bounds.
\end{proof}

\subsection{The shifted exponential server}

\begin{theorem}\label{s:thm:main}
Let \(s_0\ge0\), \(\nu>0\), let \(F\) be the law of \(s_0+E\) with \(E\sim\Exp(\nu)\), and let \(\mu=(s_0+1/\nu)^{-1}\). For every \(\lambda\in(0,\mu)\),
\begin{equation}\label{s:eq:main}
C^{\N}_F(\lambda)=C^{\WF}_F(\lambda)=C^{\FF}_F(\lambda)=\lambda\log\frac{\nu(1-\lambda s_0)}{\lambda}\quad\text{nats per second}.
\end{equation}
The same value is the capacity at output rate \(\lambda\) with the causal feedback of \cite{AV}. In particular, feedback does not increase capacity for any member of the nonmemoryless family \(s_0>0\). Equality after optimizing the output rate is established in Corollary~\ref{s:cor:unconstrained}.
\end{theorem}

\begin{proof}
Let \(\lt=\lambda/(1-\lambda s_0)\in(0,\nu)\), as in the proof of Theorem~\ref{s:thm:shift}.

\emph{Upper bound.} Differential entropy is translation invariant, so \(H(F)=H(\Exp(\nu))=1-\log\nu\) and \(\varphi_F(m)=\sup H(W+E)\). Among nonnegative random variables with mean \(m+1/\nu\), the exponential law has the largest differential entropy. Hence \(\varphi_F(m)\le 1+\log(m+1/\nu)\). With \(m=1/\lambda-1/\mu\) we have \(m+1/\nu=1/\lambda-s_0=1/\lt\). Proposition~\ref{s:prop:conv} then gives
\[
C^{\FF}_F(\lambda)\le\lambda\big[(1-\log\lt)-(1-\log\nu)\big]=\lambda\log(\nu/\lt)=\lambda\log\frac{\nu(1-\lambda s_0)}{\lambda}.
\]

\emph{Lower bound.} By Proposition~\ref{s:prop:ach}(a), \(C^{\N}_{\Exp(\nu)}(\lt)\ge\lt\log(\nu/\lt)\); this is the achievability half of the exponential-server formula of \cite{AV} (see also \cite{SV06}). By the direction (\(\ge\)) in the proof of Theorem~\ref{s:thm:shift}, with \(\mathsf X=\N\) and \(F_0=\Exp(\nu)\),
\[
C^{\N}_F(\lambda)\ge(1-\lambda s_0)\,\lt\log(\nu/\lt)=\lambda\log(\nu/\lt).
\]
Together with \eqref{s:eq:order} and Remark~\ref{s:rem:variants}, the lower and upper bounds prove \eqref{s:eq:main}.
\end{proof}

\begin{corollary}\label{s:cor:unconstrained}
Under the assumptions of Theorem~\ref{s:thm:main},
\[
C^{\N}_F=C^{\WF}_F=C^{\FF}_F=\max_{0<\lambda<\mu}\lambda\log\frac{\nu(1-\lambda s_0)}{\lambda}=
\begin{cases} W_0(\nu s_0/e)/s_0, & s_0>0,\\ \nu/e, & s_0=0,\end{cases}
\]
where \(W_0\) is the principal branch of the Lambert \(W\) function. The maximum is attained at the output rate whose reduced rate \(\lt\) equals the capacity.
\end{corollary}

For the Lambert \(W\) function used here, see Corless et al. \cite{CGHJK96}.
\begin{proof}
Codes at a fixed output rate are admissible for the unconstrained capacity, so \(C^{\N}_F\ge\sup_\lambda C^{\N}_F(\lambda)\). Conversely, by Proposition~\ref{s:prop:conv} and the bound on \(\varphi_F\) in the proof of Theorem~\ref{s:thm:main}, \(C^{\FF}_F\le\sup_{0<\lambda\le\mu}\lambda\log(\nu(1-\lambda s_0)/\lambda)\), and the value at \(\lambda=\mu\) is \(0\); then use \eqref{s:eq:order}. For the closed form, write \(t=\lt\), so that \(\lambda=t/(1+s_0t)\) and the objective equals \(\phi(t)=t\log(\nu/t)/(1+s_0t)\) for \(t\in(0,\nu)\). Its derivative \(\phi'(t)=(\log(\nu/t)-1-s_0t)/(1+s_0t)^2\) has the sign of a strictly decreasing function of \(t\) that is positive near \(0\) and negative at \(\nu\). So \(\phi\) is maximized at the unique solution \(t^*\) of \(\log(\nu/t^*)=1+s_0t^*\), where \(\phi(t^*)=t^*\). For \(s_0>0\) this equation reads \(s_0t^*e^{s_0t^*}=\nu s_0/e\), so \(s_0t^*=W_0(\nu s_0/e)\); for \(s_0=0\), \(t^*=\nu/e\).
\end{proof}

\begin{corollary}[A nonmemoryless equality family]\label{s:cor:refute}
For \(s_0>0\) the law \(s_0+\Exp(\nu)\) has a density, finite capacity and unbounded support, and it is not memoryless. Indeed, for \(0<s<s_0<t\), \(\Pr(S>s+t\mid S>s)=e^{-\nu(s+t-s_0)}\ne e^{-\nu(t-s_0)}=\Pr(S>t)\). Nevertheless full feedback does not increase the capacity, at any output rate or overall. This is a counterexample to the Anantharam--Verd\'u hypothesis as formulated in \cite{AV,ST}.
\end{corollary}

\begin{remark}\label{s:rem:main}
(a) \emph{Optimal output law.} Let \(\tilde a\) be the points of a Poisson process of rate \(\lt\) and transmit \(a_k=\tilde a_k+(k-1)s_0\). If the exponential queue fed by \(\tilde a\) is in its stationary regime, its departures form a Poisson process of rate \(\lt\) by Burke's theorem \cite{Burke56}, so by Lemma~\ref{s:lem:time} the inter-departure times of the shifted queue are i.i.d.\ with law \(s_0+\Exp(\lt)\), the entropy-maximizing law in the upper bound. The construction in Section~\ref{g:equality} realizes that law from an empty start.

(b) \emph{Weak feedback.} Theorem~\ref{s:thm:main} determines the weak-feedback capacity of a non-memoryless service law with unbounded support: for \(s_0+\Exp(\nu)\), weak feedback already achieves the full-feedback capacity.

(c) \emph{Variants of the definitions.} The code transformations in Theorem~\ref{s:thm:shift} act message by message and realization by realization. They preserve the error probability of each message and change the expected last departure time of each message by exactly \(ns_0\). Hence Theorem~\ref{s:thm:shift} also holds with maximal instead of average error probability, or with the constraint \(\E[d_n]\le T\) imposed for every message; the same applies to Theorem~\ref{s:thm:dshift}. Proposition~\ref{s:prop:conv} holds a fortiori under these stricter requirements, so Theorem~\ref{s:thm:main} holds under them whenever the exponential-server capacity formula does.

(d) \emph{Consistency.} For \(0<\lambda<\mu\) and \(s_0>0\) one has \(\nu(1-\lambda s_0)>\mu\). Therefore \(C^{\N}_F(\lambda)>\lambda\log(\mu/\lambda)\), in accordance with the fact that among service laws with mean \(1/\mu\) the exponential law has the smallest capacity \cite{AV}.

\end{remark}

\subsection{Discrete time}\label{s:sec:disc}

We use the discrete-time model of Section~\ref{s:sec:model}. Lemma~\ref{s:lem:time} holds verbatim in integer arithmetic. The running maximum in its second part can, however, create ties, which strictly increasing codewords do not allow. The following variant avoids this.

\begin{lemma}[Strict running recursion]\label{s:lem:strict}
Let \((\tilde a_k)_{k\ge1}\) be integers with \(\tilde a_1\ge0\), let \((\sigma_k)_{k\ge1}\) be integers with \(\sigma_k\ge1\), and define \((\tilde b_k,\tilde d_k)\) from \(\tilde a\) and \(\sigma\) as in Lemma~\ref{s:lem:time}. Put \(\tilde a^*_1=\tilde a_1\) and \(\tilde a^*_k=\max(\tilde a_k,\tilde a^*_{k-1}+1)\) for \(k\ge2\). Then \(\tilde a^*\) is strictly increasing, the recursion driven by \(\tilde a^*\) yields the same \((\tilde b_k,\tilde d_k)\) as the recursion driven by \(\tilde a\), and \(\tilde a^*_k+1\le\tilde d_k\) for all \(k\).
\end{lemma}

\begin{proof}
Strict increase holds by construction. For \(k=1\) both recursions use \(\tilde a_1\ge0\), so \(\tilde b_1=\tilde a^*_1\) and \(\tilde d_1=\tilde a^*_1+\sigma_1\ge\tilde a^*_1+1\). Suppose the two recursions agree up to index \(k-1\), with common departure time \(D=\tilde d_{k-1}\ge\tilde a^*_{k-1}+1\). Then
\[
\max(\tilde a^*_k,D)=\max(\tilde a_k,\tilde a^*_{k-1}+1,D)=\max(\tilde a_k,D)=\tilde b_k ,
\]
so the two recursions have the same start and departure times at index \(k\), and \(\tilde d_k=\tilde b_k+\sigma_k\ge\tilde a^*_k+1\) because \(\tilde b_k\ge\tilde a^*_k\) and \(\sigma_k\ge1\).
\end{proof}

\begin{theorem}[Discrete shift equivariance]\label{s:thm:dshift}
Let \(F_0\) be a law on \(\{1,2,\dots\}\) with mean \(0<1/\mu_0<\infty\), let \(s_0\ge0\) be an integer, and let \(F\) be the law of \(s_0+S_0\) with \(S_0\sim F_0\). In the discrete-time model, \eqref{s:eq:equiv} holds for \(\mathsf X\in\{\N,\WF,\FF\}\) and every \(\lambda\in(0,\mu)\). The same is true if codewords are only required to be nondecreasing. In particular, Corollary~\ref{s:cor:invariance} holds in discrete time for integer shifts.
\end{theorem}

\begin{proof}
Follow the proof of Theorem~\ref{s:thm:shift}, with Lemma~\ref{s:lem:time} in integer arithmetic. In the direction (\(\ge\)), a strictly increasing \(\tilde a\) gives \(a_k-a_{k-1}=\tilde a_k-\tilde a_{k-1}+s_0\ge1+s_0\), so the new codewords are strictly increasing. In the direction (\(\le\)), the encoder emits \(\tilde a^*_k\) from Lemma~\ref{s:lem:strict} instead of the running maximum. It can compute \(\tilde a^*_k\) from \(\tilde a_k\) and its own previous output, and \(\tilde a^*\) is strictly increasing with \(\tilde a^*_1=a_1\ge0\). Since the service times \(S_{0,k}\) are at least \(1\), Lemmas~\ref{s:lem:time} and~\ref{s:lem:strict} and induction on \(k\) show that the \(F_0\)-queue produces exactly \(\tilde b_k=b_k-(k-1)s_0\) and \(\tilde d_k=d_k-ks_0\). The rest of the proof is unchanged. If codewords need only be nondecreasing, the proof of Theorem~\ref{s:thm:shift} applies verbatim.
\end{proof}

The formula \(\Hb(\lt)-(\lt/p)\Hb(p)\) for the capacity of the \(\Geom(p)\) server was obtained by Bedekar and Azizoglu \cite{BA98} for their slotted model. In the convention used here, its achievability half is Proposition~\ref{s:prop:ach}(b), and its converse half is the case \(s_0=0\) of the upper bound in the proof of the following theorem.

\begin{theorem}\label{s:thm:disc}
Let \(s_0\ge0\) be an integer, \(0<p<1\), \(F\) the law of \(S=s_0+G\) with \(G\sim\Geom(p)\), and \(\mu=(s_0+1/p)^{-1}\). For every \(\lambda\in(0,\mu)\), with \(\lt=\lambda/(1-\lambda s_0)\),
\[
C^{\N}_F(\lambda)=C^{\WF}_F(\lambda)=C^{\FF}_F(\lambda)=(1-\lambda s_0)\big[\Hb(\lt)-(\lt/p)\Hb(p)\big].
\]
The same holds if codewords are only required to be nondecreasing. For \(s_0\ge1\), the law of \(S\) is supported on \(\{s_0+1,s_0+2,\dots\}\subseteq\{2,3,\dots\}\); it is neither geometric on \(\{1,2,\dots\}\) nor geometric on \(\{0,1,\dots\}\), and it is not memoryless.
\end{theorem}

\begin{proof}
First, \(\lambda<\mu\) is equivalent to \(\lt<p\). By the direction (\(\ge\)) in the proof of Theorem~\ref{s:thm:dshift}, with \(\mathsf X=\N\) and \(F_0=\Geom(p)\), and by Proposition~\ref{s:prop:ach}(b),
\[
C^{\N}_F(\lambda)\ge(1-\lambda s_0)\,C^{\N}_{\Geom(p)}(\lt)\ge(1-\lambda s_0)\big[\Hb(\lt)-(\lt/p)\Hb(p)\big].
\]

For the upper bound, repeat the full-feedback bound in Proposition~\ref{prop:capacity-bound} with \(T=n/\lambda\). The service entropy is \(H(S)=H(G)=\Hb(p)/p\), and the additive output \(Y_k=W_k+S_k\) is an integer with \(Y_k\ge s_0+1\). Among such random variables with mean \(y\), the shifted geometric law has the largest entropy, equal to \(\psi(y-s_0)\) with \(\psi(x)=x\log x-(x-1)\log(x-1)\), the entropy of \(\Geom(1/x)\). The function \(\psi\) is nondecreasing and concave on \([1,\infty)\). Since \(\sum_k\E[Y_k]=\E[d_n]\le n/\lambda\),
\[
\sum_kH(Y_k)\le\sum_k\psi(\E[Y_k]-s_0)\le n\,\psi(1/\lambda-s_0)=n\,\psi(1/\lt)=n\,\Hb(\lt)/\lt ,
\]
and the full-feedback bound yields
\[
C^{\FF}_F(\lambda)\le\lambda\Big[\frac{\Hb(\lt)}{\lt}-\frac{\Hb(p)}{p}\Big]=(1-\lambda s_0)\Big[\Hb(\lt)-\frac{\lt}{p}\Hb(p)\Big].
\]
Together with \eqref{s:eq:order}, this proves the displayed equality. If ties \(a_{k-1}=a_k\) are allowed, the upper bound applies verbatim and the codes used for the lower bound remain admissible.

For the last claims, \(S\ge s_0+1\ge2\) almost surely, so \(S\) is not geometric on \(\{1,2,\dots\}\) or on \(\{0,1,\dots\}\). Moreover, \(\Pr(S>1+s_0\mid S>1)=1-p\ne1=\Pr(S>s_0)\) and \(\Pr(S\ge s_0+3\mid S\ge1)=(1-p)^2\ne1-p=\Pr(S\ge s_0+2)\), so \(S\) violates both integer forms of the memoryless property.
\end{proof}

\section{Two unbounded service families}\label{sec:explicit}
We give one continuous and one slotted family with unbounded support. For both we bound the gain at every interior rate and after rate optimization. The proofs use the full-feedback formula and weak-feedback converse \eqref{eq:public-full}--\eqref{eq:public-weak}, together with bounded witnesses and Pinsker's inequality.

Write \(G(t)=-\log(1-t)-t\log(t)/(1-t)\) for the entropy of a geometric law on \(\{0,1,\ldots\}\) with tail ratio \(t\).
\subsection{Continuous staircase densities}
Let \(0<a<1\), let \(\Pr(K=k)=(1-a)a^k\) for \(k\ge0\), and independently let \(U\) be uniform on \([0,1)\). Set \(S=K+U\). This service has density \((1-a)a^{\lfloor s\rfloor}\) on \(s\ge0\), mean \(a/(1-a)+1/2\), and differential entropy \(G(a)\). It has unbounded support and is not an exponential law or a deterministic translate of one.

For \(b\in(a,1)\), set
\begin{equation}
 m=\frac b{1-b}-\frac a{1-a},\quad
 \lambda=\left(\frac b{1-b}+\frac12\right)^{-1},\quad
 r=\frac{(1-b)(b-a)}{1-a}.\label{e:eq:continuous-params}
\end{equation}
As \(b\) varies, \(\lambda\) covers every interior output rate for this service.

\begin{theorem}\label{e:thm:continuous}
For the service law above,
\[
 C^{\FF}(\lambda)=\lambda\{G(b)-G(a)\},\qquad
 C^{\FF}(\lambda)-C^{\WF}(\lambda)\ge\frac{\lambda r^4}{32}>0.
\]
The same lower bound holds with \(C^{\N}\) in place of \(C^{\WF}\).
\end{theorem}

\begin{proof}
Let \(Q_b\) have density \(q_b(y)=(1-b)b^{\lfloor y\rfloor}\) for \(y\ge0\). For every deterministic \(w\ge0\), \(\E\lfloor w+U\rfloor=w\). Thus for \(Y=W+S\) with \(\E W\le m\),
\begin{equation}
 G(b)-H(Y)=D(P_Y\Vert Q_b)+(-\log b)(m-\E W)\ge D(P_Y\Vert Q_b).\label{e:eq:continuous-kl}
\end{equation}
This follows directly by integrating \(-\log q_b(Y)\); all terms are finite. Indeed \(Y\) has bounded density and bounded mean, giving finite lower and upper entropy bounds.

The bound is attained by an independent integer-valued \(J\) with generating function
\begin{equation}
 \E z^J=\frac{1-b}{1-a}\frac{1-az}{1-bz}.\label{e:eq:J}
\end{equation}
Its mass at zero is \((1-b)/(1-a)\), and its mass at \(j\ge1\) is \(r b^{j-1}\). These are positive and sum to one. Moreover \(\E J=m\), \(J+K\) is geometric with tail ratio \(b\), and \(J+S\) has law \(Q_b\). This proves the full-feedback formula.

For any weak-feedback idle variable \(W=(X-S_1)_+\), its restriction to \((0,\infty)\) has a density at most \(c=1-a\): conditioning on \(X=x\) gives density \(f_S(x-w)\boldsymbol1_{0<w<x}\). An atom at zero is allowed.

For \(0<\epsilon<1/2\), let
\[
 \phi_\epsilon(w)=\left(1-\frac{|w-1|}{\epsilon}\right)_+.
\]
On \(y\ge0\), define the bounded function
\begin{equation}
 g_\epsilon(y)=\frac1\epsilon\boldsymbol1_{[0,\epsilon)}(y)
 -\frac1{c\epsilon}\boldsymbol1_{[1-\epsilon,1)}(y)
 +\frac1{c\epsilon}\boldsymbol1_{[1,1+\epsilon)}(y).\label{e:eq:witness}
\end{equation}
The intervals are disjoint, so its range is \(2/(c\epsilon)\). Its essential identity is
\begin{equation}
 \E[g_\epsilon(w+S)]=\phi_\epsilon(w)\qquad(w\ge0).\label{e:eq:kernel}
\end{equation}
To verify it, derivatives of \(\phi_\epsilon\) are interpreted almost everywhere. Write \eqref{e:eq:witness} as
\(-\phi_\epsilon'(y)/c-\phi_\epsilon'(y+1)\). Since its support lies below \(2\), only \(K=0,1\) contribute. Integration over the corresponding unit intervals gives
\[
 c\int_w^{w+1}g_\epsilon(y)\,dy=\phi_\epsilon(w)-a\phi_\epsilon(w+1),\qquad
 ca\int_{w+1}^{w+2}g_\epsilon(y)\,dy=a\phi_\epsilon(w+1).
\]
Their sum proves \eqref{e:eq:kernel}, including at interval endpoints.

Consequently, weak outputs satisfy \(\E g_\epsilon(W+S)\le c\epsilon\), because the triangle has area \(\epsilon\) and vanishes at zero. Under \(Q_b\), \eqref{e:eq:J} and \eqref{e:eq:kernel} give \(\E_{Q_b}g_\epsilon=\Pr(J=1)=r\). Thus
\[
 \TV(P_{W+S},Q_b)\ge\frac{(r-c\epsilon)c\epsilon}{2}.
\]
Take \(\epsilon=r/(2c)\). Since
\[
 \frac{(1-a)^2}{4}-(1-b)(b-a)=\left(b-\frac{1+a}{2}\right)^2\ge0,
\]
we have \(r\le c/4\) and \(0<\epsilon\le1/8\). The total variation distance is at least \(r^2/8\). Equations \eqref{e:eq:continuous-kl} and \eqref{eq:public-tv} therefore give the uniform entropy deficit \(r^4/32\) for every admissible weak input. Apply \eqref{eq:public-full}--\eqref{eq:public-weak}.
\end{proof}

For example, \(a=1/2\), \(b=2/3\) gives \(\E S=3/2\), \(m=1\), \(\lambda=2/5\), \(r=1/9\), and
\begin{equation}
 C^{\FF}(2/5)=\frac25\log\frac{27}{16},\qquad
 C^{\FF}(2/5)-C^{\WF}(2/5)\ge\frac1{524880}.\label{e:eq:continuous-example}
\end{equation}

\subsection{Paired geometric laws in slots}
Let \(K\) have the same geometric law as above, let \(B\) be an independent fair bit, and set \(S=1+B+2K\). Here \(\E S=3/2+2a/(1-a)\) and \(H(S)=\log2+G(a)\). For \(b\in(a,1)\) set
\begin{equation}
 m=2\left(\frac b{1-b}-\frac a{1-a}\right),\qquad
 \lambda=\left(\frac32+\frac{2b}{1-b}\right)^{-1},\qquad
 \delta=\frac{a(b-a)(1-b)}{2(2+2a-a^2)}.\label{e:eq:discrete-params}
\end{equation}

\begin{theorem}\label{e:thm:discrete}
For this slotted service law,
\[
 C^{\FF}(\lambda)=\lambda\{G(b)-G(a)\},\qquad
 C^{\FF}(\lambda)-C^{\WF}(\lambda)\ge2\lambda\delta^2>0.
\]
The same bound holds with \(C^{\N}\) in place of \(C^{\WF}\).
\end{theorem}

\begin{proof}
Define \(Q_b(1+2k)=Q_b(2+2k)=(1-b)b^k/2\). For each integer \(w\ge0\),
\(\E\lfloor(w+B)/2\rfloor=w/2\). Thus for \(Y=W+S\),
\begin{equation}
 \log2+G(b)-H(Y)=D(P_Y\Vert Q_b)+\frac{-\log b}{2}(m-\E W)\ge D(P_Y\Vert Q_b).\label{e:eq:discrete-kl}
\end{equation}
The upper bound is attained by \(W=2J\) with \eqref{e:eq:J}; its mean is \(m\) and \(Y\) has law \(Q_b\).

Write \(p_j=\Pr(S=j)\) and \(w_j=\Pr(W=j)\). For every \(j\ge1\), \(p_{j+1}\ge a p_j\). Hence \(W=(X-S_1)_+\) satisfies
\[
 w_1=\sum_{x\ge2}\Pr(X=x)p_{x-1}\ge a\sum_{x\ge3}\Pr(X=x)p_{x-2}=a w_2.
\]
Put \(c=(1-a)/2\) and \(y_j=\Pr(W+S=j)\). The first three convolution probabilities are
\[
 y_1=cw_0,\qquad y_2=c(w_0+w_1),\qquad y_3=c(aw_0+w_1+w_2).
\]
It follows that
\[
 L(P_Y):=(a^2-a-1)y_1+(a+1)y_2-a y_3=c(w_1-a w_2)\ge0.
\]
In contrast, \(L(Q_b)=-a(b-a)(1-b)/2\). The test function is zero outside \(\{1,2,3\}\) and has range \(2+2a-a^2\). Thus \(\TV(P_Y,Q_b)\ge\delta\). Apply \eqref{eq:public-tv}, \eqref{e:eq:discrete-kl}, and the operational bounds.
\end{proof}

At \(a=1/2\), \(b=2/3\), we have \(\E S=7/2\), \(m=2\), \(\lambda=2/11\) and \(\delta=1/198\). In particular,
\begin{equation}
 C^{\FF}(2/11)=\frac2{11}\log\frac{27}{16},\qquad
 C^{\FF}(2/11)-C^{\WF}(2/11)\ge\frac1{107811}.\label{e:eq:discrete-example}
\end{equation}

\subsection{Optimizing the output rate}
Pointwise strict inequalities alone do not imply a strict inequality between suprema. The explicit bounds above provide the needed uniform separation.

\begin{corollary}\label{e:cor:optimized}
For every \(a\in(0,1)\) in either family, \(C^{\N}\le C^{\WF}<C^{\FF}\). For \(a=1/2\), quantitative optimized gaps are
\[
 C^{\FF}-C^{\WF}\ge
 \begin{cases}
 2401/11708708112,&\text{continuous time},\\
 7/3969405,&\text{slots}.
 \end{cases}
\]
\end{corollary}

\begin{proof}
Let \(F(b)=\lambda(b)[G(b)-G(a)]\) and let \(d(b)\) denote the positive gap in the corresponding theorem. Both extend continuously to \([a,1]\), with value zero at the endpoints. For \(b\uparrow1\), this follows from \(G(b)=O(1+|\log(1-b)|)\) and \(\lambda(b)=O(1-b)\). The positive maximum \(F_*\) is attained in \((a,1)\). The continuous function \(F-d\) is strictly below \(F_*\) everywhere on \([a,1]\): in the interior either \(F<F_*\) or \(d>0\), and at the endpoints its value is zero. Its compact-domain maximum is therefore strictly below \(F_*\). This establishes optimized strictness without assuming a uniform gap over the entire open interval.

For the stated rational bounds, set \(a=1/2\) and \(x=b/(1-b)\). Then \(x>1\) and
\[
 g(x)=(x+1)\log(x+1)-x\log x,\quad
 F_c(x)=\frac{g(x)-2\log2}{x+1/2},\quad
 F_d(x)=\frac{g(x)-2\log2}{2x+3/2}.
\]
The derivative numerators are respectively
\[
 2\log2-\tfrac12\log(x(x+1)),\qquad
 4\log2-\tfrac12\log(x^3(x+1)).
\]
They decrease strictly and have their unique roots in \((2,8)\). Thus outside \([2,8]\), \(F_c\) and \(F_d\) are bounded by the larger of their values at \(2\) and \(8\). Direct rational logarithm enclosures give, for each \(F=F_c,F_d\),
\begin{equation}
 F(3)-\max\{F(2),F(8)\}>1/100.\label{e:eq:log-inequalities}
\end{equation}
These inequalities can also be checked by the convergent series
\(\log t=2\sum_{k\ge0}u^{2k+1}/(2k+1)\), \(u=(t-1)/(t+1)\), for \(t=2,3\); the checker \texttt{verification/explicit/verify.py} uses rational arithmetic and an explicit geometric tail bound.

Within \(x\in[2,8]\), equivalently \(b\in[2/3,8/9]\), we have \(r\ge7/81\), \(\lambda_c\ge2/17\), \(\delta\ge7/1782\), and \(\lambda_d\ge2/35\). Therefore
\[
 d_c\ge\frac2{17}\frac{(7/81)^4}{32}=\frac{2401}{11708708112},\qquad
 d_d\ge\frac4{35}(7/1782)^2=\frac7{3969405}.
\]
Each rational number is below \(1/100\). Since the full-feedback maximum is at least \(F(3)\), \eqref{e:eq:log-inequalities} bounds the contribution outside this interval; the displayed uniform bounds control the contribution inside it. This proves the claim.
\end{proof}

\section{Exponential mixtures}\label{sec:mixtures}
For a nonconstant rate mixture \(S\mid R\sim\Exp(R)\), we prove strict gain when \(R\ge a>0\), \(\E R^2<\infty\), and \(0<\lambda\le a\). The pair of consecutive output gaps depends on a common service time. Keeping that dependence gives a weak-feedback converse even in examples for which the single-output upper bounds agree. Appendix~\ref{sec:shifts} gives the corresponding shift transformation.

\subsection{An upper bound from pairs of outputs}
Let \(S_i\) be i.i.d. copies of \(S\), let \(a_i\) be nondecreasing arrivals, and write
\[
 b_i=\max(a_i,d_{i-1}),\quad d_i=b_i+S_i,\quad d_0=0,
 \quad Y_i=d_i-d_{i-1}=W_i+S_i.
\]
Set \(m=1/\lambda-\E S\). Full feedback has the classical formula \cite{AV,AT}
\begin{equation}
 C^{\FF}(\lambda)=\lambda\left[\sup_{W\ge0,\,\E W\le m}H(W+S)-H(S)\right],
 \label{m:eq:ff}
\end{equation}
where \(W\) is independent of \(S\). Also \(C^{\N}\le C^{\WF}\le C^{\FF}\) at each rate.

\begin{lemma}[Two-output weak-feedback converse]\label{m:lem:pair}
If \(S\) has bounded density, positive finite mean and finite differential entropy, define
\[
 K_S(m)=\max H(V+S_1,(X-S_1)_++S_2),
\]
over joint laws of \(V,X\ge0\) independent of \(S_1,S_2\), with
\(\E V+\E(X-S_1)_+\le2m\). The maximum exists, is upper semicontinuous in \(m>0\), and
\begin{equation}
 C^{\WF}(\lambda)\le\lambda[K_S(m)/2-H(S)].\label{m:eq:pair}
\end{equation}
\end{lemma}
\begin{proof}
Weak-feedback codes may be normalized to \(a_i\ge b_{i-1}\) without changing starts or departures. Put \(X_{i+1}=a_{i+1}-b_i\). Both \(W_i\) and \(X_{i+1}\) are functions of the message and services preceding \(S_i\); in particular they are jointly independent of \(S_i,S_{i+1}\). Thus
\[
 (Y_i,Y_{i+1})=(W_i+S_i,(X_{i+1}-S_i)_++S_{i+1}).
\]
Subadditivity over disjoint pairs, followed by concavity under mixing their input laws, gives \(H(Y^n)\le nK_S(m)/2\) for even \(n\). The average cost constraint follows from \(\sum_i\E W_i\le nm\). Given the message and past departures, the encoder's starts and arrivals can be reconstructed recursively, hence \(H(Y^n\mid M)=nH(S)\). Fano's inequality yields \eqref{m:eq:pair}.

To show that the maximum is attained, \(X\le(X-S_1)_++S_1\) gives \(\E(V+X)\le2m+\E S\). The feasible input set is tight and closed under weak convergence, since the expected nonnegative continuous cost is lower semicontinuous. The output map is continuous. Conditional on \(V=v,X=x\), the map from \((S_1,S_2)\) to the pair is triangular, injective and has unit Jacobian a.e.; its density is at most \(\|f_S\|_\infty^2\). All outputs have bounded mean sum and finite entropy.

For \(P_j\Rightarrow P\) with mean sums at most \(L\), comparison to the product exponential density \(q_\eta(y)=\eta^2e^{-\eta(y_1+y_2)}\) and lower semicontinuity of relative entropy give
\[
 \limsup_j H(P_j)\le H(P)+\eta\{L-\E_P(Y_1+Y_2)\}.
\]
Let \(\eta\downarrow0\). This proves entropy upper semicontinuity and attainment. The same argument works for converging budgets. An unpaired output for odd \(n\) contributes at most \(1+\log(n/\lambda)=O(\log n)\), and the pair budget tends to \(m\). The bound therefore holds for odd block lengths in the limit.
\end{proof}

\subsection{An obstruction near zero}
\begin{lemma}[Small-square boundary]\label{m:lem:atom}
If \(f_S\) is bounded and continuous at zero, \(c=f_S(0)>0\), then for any independent pair input \((V,X)\),
\[
 \lim_{\varepsilon\downarrow0}\varepsilon^{-2}
 \Pr(V+S_1\le\varepsilon,(X-S_1)_++S_2\le\varepsilon)
 =c^2\Pr(V=0,X=0).
\]
Consequently, independent \(\Exp(\lambda)\) outputs require \(\Pr(X=0)\ge(\lambda/c)^2\).
\end{lemma}
\begin{proof}
For fixed \((v,x)\ne(0,0)\), the event is empty for sufficiently small \(\varepsilon\). At \((0,0)\) its probability is \(F_S(\varepsilon)^2\). The conditional joint density is bounded by \(\|f_S\|_\infty^2\), so dominated convergence applies after division by \(\varepsilon^2\).
\end{proof}

\begin{lemma}[An idle-time atom bound from the hazard rate]\label{m:lem:hazard}
Let \(S\mid R=r\sim\Exp(r)\), where \(R\) is nonconstant, \(R\ge a>0\), and \(m_2=\E R^2<\infty\). Put \(c=\E R\), \(\sigma^2=m_2-c^2\). If \(X\ge0\) is independent of \(S_1,S_2\) and \((X-S_1)_++S_2\sim\Exp(\lambda)\) with \(0<\lambda\le a\), then
\begin{equation}
 \Pr(X=0)<\left(\frac\lambda c\right)^2-\frac{\lambda\sigma^2}{c^3}.
 \label{m:eq:hazard}
\end{equation}
\end{lemma}
\begin{proof}
The service density \(f(s)=\E[Re^{-Rs}]\) satisfies \(f(0)=c\), \(f'(0+)=-m_2\), and \(f\le c\). Let \(Z=(X-S_1)_+\), \(q=\Pr(Z=0)\) and \(p=\Pr(X=0)\). For \(z>0\), the positive part of \(Z\) has density
\[
 k(z)=\E[f(X-z)\mathbf1_{\{X>z\}}],\qquad
 k(0+)=\E[f(X)\mathbf1_{\{X>0\}}],
\]
by bounded convergence. Its convolution with \(S_2\) satisfies
\[
 f_Y(0+)=cq=\lambda,\qquad
 f_Y'(0+)=-m_2q+c\,k(0+)=-\lambda^2.
\]
Thus \(q=\lambda/c\) and \(k(0+)=\lambda(m_2-c\lambda)/c^2\).

For every \(x>0\), strict negative covariance of \(R\) and \(e^{-Rx}\) gives
\[
 f(x)<c\,\overline F_S(x).
\]
Since \(q<1\) (because \(\lambda\le a<c\)), \(\Pr(X>0)>0\), and therefore
\[
 k(0+)<c\,\E[\overline F_S(X)\mathbf1_{\{X>0\}}]=c(q-p).
\]
Substitution gives \eqref{m:eq:hazard}. All differentiations at zero use \(\E R^2<\infty\); no higher moments or density of \(X\) are required.
\end{proof}
For positive variance, the bound is incompatible with independence of the two exponential output gaps by Lemma~\ref{m:lem:atom}.

\subsection{Extension to arbitrary mixing distributions}
\begin{theorem}\label{m:thm:mixture}
Let \(S\mid R\sim\Exp(R)\), where \(R\) is nonconstant, \(R\ge a>0\), and \(\E R^2<\infty\). Put \(c=\E R\) and \(\sigma^2=\operatorname{Var}(R)\). Then, for every \(0<\lambda\le a\),
\begin{equation}
 C^{\N}(\lambda)\le C^{\WF}(\lambda)<C^{\FF}(\lambda)
 =\lambda[1-\log\lambda-H(S)].\label{m:eq:general}
\end{equation}
The one-letter weak-feedback entropy bound is itself strict whenever
\(0<\lambda\le\min(a,\sigma^2/c)\).
\end{theorem}
\begin{proof}
First establish that an exponential output is achievable with full feedback. For a finite mixture with ordered distinct rates \(r_1<\cdots<r_k\), write
\[
 L(z)=\sum_i\frac{\theta_i r_i}{z+r_i},\qquad
 L_W(z)=\frac{\lambda}{(z+\lambda)L(z)}.
\]
The zeros of \(L(-q)\) are simple and interlace the component rates, \(a_j\in(r_j,r_{j+1})\). The atom of \(W\) is \(\lambda/(\sum_i\theta_i r_i)\). The remaining partial-fraction coefficients are
\[
 A_0=\frac{\lambda}{L(-\lambda)}\ge0,\qquad
 A_j=\frac{\lambda}{(\lambda-a_j)L'(-a_j)}>0.
\]
At \(\lambda=r_1\), the first pole cancels and \(A_0=0\). Normalization follows from \(L_W(0)=1\) and the mean is \(1/\lambda-\E S\). The one-rate case is the usual exponential deconvolution (including a zero idle time at equality).

For general \(R\), choose finitely supported \(R_n\ge a\) converging almost surely to \(R\). Then \(\E(1/R_n)\to\E(1/R)\) by dominated convergence. Their services \(S_n\) converge weakly to \(S\). For the independent \(W_n\) just constructed, \(W_n+S_n\sim\Exp(\lambda)\) and \(\E W_n=1/\lambda-\E S_n\le1/\lambda\). Tightness gives a subsequence \(W_n\Rightarrow W\); independence passes to the product limit, and \(W+S\sim\Exp(\lambda)\). Taking expectations in this last identity shows \(\E W=1/\lambda-\E S\). This proves full-feedback attainability. Also \(\E S\le1/a\), \(f_S\le c\), so \(H(S)\) is finite, bounded below by \(-\log c\) and above by \(1+\log\E S\).

Every feasible pair has mean sum at most \(2/\lambda\). Its entropy is at most \(2(1-\log\lambda)\), with equality only for independent \(\Exp(\lambda)\) outputs. Lemmas~\ref{m:lem:atom}--\ref{m:lem:hazard} exclude that pair. Lemma~\ref{m:lem:pair} supplies attainment and therefore a strict entropy and operational gap. Finally, if \(\lambda\le\sigma^2/c\), \eqref{m:eq:hazard} would force \(\Pr(X=0)<0\) even for one exponential marginal. The one-letter feasible family is compact by \(\E X\le\E(X-S)_++\E S\); the same entropy argument gives strictness of its supremum.
\end{proof}

\textbf{A continuous example.} Take \(R\sim\mathrm{Uniform}[1,2]\). Then \(c=3/2\), \(\sigma^2=1/12\), \(\E S=\log2\), and \eqref{m:eq:general} holds for every \(0<\lambda\le1\). At \(\lambda=1/2\), an exponential second output would require \(\Pr(X=0)<8/81\), while independence requires at least \(1/9=9/81\).

Moreover, \(H(S)\ge\E[1-\log R]=2-2\log2>0\), so \(\lambda_*=e^{-H(S)}\le4/e^2<1\). The unique peak of the global exponential entropy envelope lies inside the proved interval. Upper semicontinuity of the pair bound near that peak yields \(C^{\WF}<C^{\FF}=e^{-H(S)}\) after rate optimization as well.

\subsection{Inversion for finite mixtures}\label{sec:finite-inversion}

For a finite mixture we can solve directly for the tail of the weak-feedback input.

\begin{lemma}[Injectivity of the finite exponential-tail operator]\label{f:injective}
Let \(0<r_1<\cdots<r_k\), \(\theta_i>0\), and \(\sum_i\theta_i=1\). Set
\[
f_S(s)=\sum_{i=1}^k\theta_i r_i e^{-r_i s},\quad L(z)=\sum_{i=1}^k\frac{\theta_i r_i}{z+r_i},\quad
c=\sum_i\theta_i r_i,\quad m_2=\sum_i\theta_i r_i^2.
\]
Then \(T_Sh(r)=\E h(r+S)\) is injective on bounded right-continuous functions on \([0,\infty)\). For \(0<\lambda\le r_1\), the idle law with Laplace transform \(\lambda/((z+\lambda)L(z))\) has atom \(p_0=\lambda/c\) and a density that is a finite sum of exponential components with nonnegative coefficients. When \(k=1\) and \(\lambda=r_1\), the law is concentrated at zero. In all cases,
\[
f_W(0+)=\frac{\lambda(m_2-c\lambda)}{c^2}.
\]
\end{lemma}
\begin{proof}
The positive-residue and interlacing argument in Theorem~\ref{m:thm:mixture} gives the asserted law. Expanding \(L(z)=c/z-m_2/z^2+O(z^{-3})\) gives the displayed density value at zero.

For injectivity suppose \(T_Sh=0\), and put \(I_i(r)=\int_0^\infty e^{-r_i s}h(r+s)\,ds\). Each \(I_i\) is bounded and locally absolutely continuous, with \(I_i'=r_iI_i-h\) almost everywhere. The relation \(\sum_i\theta_i r_iI_i=0\) implies, on differentiation, \(h=c^{-1}\sum_i\theta_i r_i^2I_i\). Thus \(I\) satisfies a constant-coefficient linear ODE on the \((k-1)\)-dimensional subspace \(\sum_i\theta_i r_iI_i=0\). An eigenmode \(I_i=v_ie^{qr}\) obeys \((r_i-q)v_i=\kappa\) for a common \(\kappa\). If \(\kappa=0\), distinct rates and the subspace constraint force \(v=0\). Otherwise \(L(-q)=0\). Its \(k-1\) distinct roots interlace the rates and are positive; hence they give the complete spectrum on that subspace. Every nonzero solution grows exponentially as \(r\to\infty\). Boundedness forces \(I=0\) and \(h=0\) almost everywhere. Right continuity then gives \(h=0\) everywhere.
\end{proof}

For a nonconstant finite mixture and an exponential target, write the positive idle tail as \(\overline F_W(r)=\sum_j u_je^{-q_jr}\) with \(u_j>0\). Any weak input producing that idle law must have survival function
\[
g(r)=\Pr(X>r)=\sum_j\frac{u_j}{L(q_j)}e^{-q_jr},
\]
by Lemma~\ref{f:injective}. Strict concavity of \(x/(x+q)\) gives \(L(q)<c/(c+q)\) for a nonconstant mixture. Since \(\sum_ju_j=1-\lambda/c\) and \(\sum_jq_ju_j=f_W(0+)\), this implies
\[
g(0)>1-\frac\lambda c+\frac{\lambda(m_2-c\lambda)}{c^3},
\quad\text{or}\quad
\Pr(X=0)<(\lambda/c)^2-\lambda(m_2-c^2)/c^3.
\]
This gives the bound of Lemma~\ref{m:lem:hazard} for finite mixtures and identifies the survival function used in the examples below.

\subsection{Exact two-rate atom identity and one-output threshold}

\begin{proposition}\label{f:twoatom}
Let \(f_S(s)=\theta\alpha e^{-\alpha s}+(1-\theta)\beta e^{-\beta s}\), where \(0<\alpha<\beta\) and \(0<\theta<1\). Set \(c=\theta\alpha+(1-\theta)\beta\) and \(a_*=\alpha\beta/c\). For \(0<\lambda\le\alpha\), an exponential weak-feedback output forces
\begin{equation}
\Pr(X=0)-(\lambda/c)^2
=-\frac{\lambda\theta(1-\theta)(\beta-\alpha)^2(c+\alpha)(c+\beta)}{2c^3(\lambda c+\alpha\beta)}<0.
\label{f:atomidentity}
\end{equation}
Consequently two consecutive outputs of the two-output representation of Lemma~\ref{m:lem:pair} cannot be independent \(\Exp(\lambda)\) variables.
\end{proposition}
\begin{proof}
Here \(L(z)=(cz+\alpha\beta)/((z+\alpha)(z+\beta))\). The target idle transform is
\[
L_W(z)=\frac{\lambda(z+\alpha)(z+\beta)}{(z+\lambda)(cz+\alpha\beta)}.
\]
It has atom \(\lambda/c\) and density \(A e^{-\lambda w}+B e^{-a_*w}\), where
\[
A=\frac{\lambda(\alpha-\lambda)(\beta-\lambda)}{\alpha\beta-c\lambda},\qquad
B=\frac{\lambda(\alpha-a_*)(\beta-a_*)}{c(\lambda-a_*)}.
\]
Both coefficients are nonnegative and \(B>0\). Put \(u=A/\lambda\), \(v=B/a_*\). Injectivity gives \(g(r)=u e^{-\lambda r}/L(\lambda)+v e^{-a_*r}/L(a_*)\). Thus \(\Pr(X=0)=1-u/L(\lambda)-v/L(a_*)\), and direct simplification gives \eqref{f:atomidentity}. If this value is negative, the marginal is itself impossible. Otherwise it still contradicts the independent-pair lower bound in Lemma~\ref{m:lem:atom}.
\end{proof}

\begin{corollary}[Exact one-output threshold]\label{f:threshold}
For \(S\sim\tfrac12\Exp(1)+\tfrac12\Exp(2)\), \(0<\lambda\le1\), and \(m=1/\lambda-3/4\),
\[
B_S(m)=A_S(m)=1-\log\lambda
\quad\Longleftrightarrow\quad
\lambda\ge\lambda_0:=\frac{\sqrt{134}-8}{12}.
\]
Below \(\lambda_0\) the one-output converse is strict. Throughout \([\lambda_0,1]\) it is inconclusive, while the operational weak-feedback capacity remains strictly below full feedback.
\end{corollary}
\begin{proof}
The forced atom simplifies to \(\lambda(72\lambda^2+96\lambda-35)/(54(3\lambda+4))\). The survival function above is a positive sum of decreasing exponentials. It is the survival function of a probability law exactly when its value at zero is at most one, equivalently when that atom is nonnegative. This gives the threshold. In the feasible case deconvolution supplies the required idle law and mean. In the infeasible case compactness of the mean-constrained input family and entropy upper semicontinuity, by the same one-dimensional argument as Lemma~\ref{m:lem:pair}, make the supremum attained; it therefore cannot equal the unique exponential entropy maximum.
\end{proof}

\begin{proposition}[Explicit equality of one-output bounds]\label{f:equalbenchmark}
For the same service at \(\lambda=1/2\), \(m=5/4\), an optimal idle law has mass \(1/3\) at zero and density
\[
f_W(w)=\tfrac3{10}e^{-w/2}+\tfrac4{45}e^{-4w/3},\qquad w>0.
\]
It is realizable as \((X-S_1)_+\) with \(X\) having mass \(31/594\) at zero and density
\[
f_X(x)=\tfrac9{22}e^{-x/2}+\tfrac{14}{81}e^{-4x/3}.
\]
Thus both one-output entropy optima equal \(1+\log2\); this is not equality of operational capacities.
\end{proposition}
\begin{proof}
The densities and atoms normalize, \(\E W=5/4\), and \(L_W(z)L_S(z)=(2z+1)^{-1}\). The positive density of \((X-S_1)_+\) is \(\int_0^\infty f_X(w+s)f_S(s)\,ds\). Using \(L_S(1/2)=11/15\) and \(L_S(4/3)=18/35\) gives the stated \(f_W\); its remaining atom is \(1/3\). The output is \(\Exp(1/2)\) and hence has maximal entropy.
\end{proof}

\subsection{A three-rate example}

\begin{proposition}\label{f:three}
For \(S\sim\tfrac35\Exp(1)+\tfrac15\Exp(2)+\tfrac15\Exp(3)\) at \(\lambda=1\), the one-output entropy bounds coincide, but \(C^{\WF}(1)<C^{\FF}(1)\). The forced weak-input atom is \(389/2048<25/64=(\lambda/f_S(0))^2\).
\end{proposition}
\begin{proof}
Here \(c=8/5\) and
\[
L(z)=\frac{2(2z+3)(2z+5)}{5(z+1)(z+2)(z+3)},\qquad
L_W(z)=\frac58+\frac{15/32}{z+3/2}+\frac{5/32}{z+5/2}.
\]
The idle tail is \(\tfrac5{16}e^{-3r/2}+\tfrac1{16}e^{-5r/2}\). Its unique weak-input survival function is
\[
\Pr(X>r)=\frac{2625}{4096}e^{-3r/2}+\frac{693}{4096}e^{-5r/2}.
\]
It is a valid probability survival function with atom \(389/2048\) at zero, proving equality of the one-output bounds. Lemma~\ref{m:lem:atom} excludes an independent optimal output pair, and Lemma~\ref{m:lem:pair} converts this exclusion into strict operational separation.
\end{proof}

\subsection{Shifted mixtures and optimized comparisons}\label{sec:shifted-mixtures}

\begin{corollary}\label{f:shiftopt}
Let \(S\) satisfy Theorem~\ref{m:thm:mixture}, and let \(S'=s_0+S\), \(s_0\ge0\), with law \(F'\). Write \(t=\lambda/(1-s_0\lambda)\). Whenever \(t\le a\),
\[
C_{F'}^{\N}(\lambda)\le C_{F'}^{\WF}(\lambda)<C_{F'}^{\FF}(\lambda)
=\lambda[1-\log t-H(S)].
\]
Define \(t_*=e^{-H(S)}\) if \(s_0=0\), and \(t_*=W_0(s_0e^{-H(S)})/s_0\) otherwise. If \(t_*\le a\), then
\[
C_{F'}^{\N}\le C_{F'}^{\WF}<C_{F'}^{\FF}=t_*.
\]
For every fixed mixture covered by that theorem, this condition holds for all sufficiently large \(s_0\).
\end{corollary}
\begin{proof}
The fixed-rate comparison follows from Theorem~\ref{s:thm:shift}. The global entropy envelope, expressed in reduced rate, is
\[
f_{s_0}(t)=\frac{t[1-\log t-H(S)]}{1+s_0t}.
\]
Its derivative has the sign of \(-\log t-H(S)-s_0t\), a strictly decreasing function with unique zero \(t_*\). At that point \(f_{s_0}(t_*)=t_*\). If \(t_*\le a\), full feedback attains the envelope there. This point is interior to \(0<t<1/\E S\): the nonconstant mixture has \(\E S<1/a\). The strict pair bound at \(t_*\) and its upper semicontinuity give a fixed deficit in a neighborhood; outside the neighborhood the envelope is uniformly below its unique maximum on the bounded rate domain, including its endpoint limits. This proves optimized strictness. Finally \(W_0(s_0e^{-H(S)})/s_0\to0\) as \(s_0\to\infty\).
\end{proof}

This corollary includes every finite nondegenerate mixture with \(e^{-H(S)}\le r_1\) in the unshifted case. It also applies to the continuous example \(R\sim\mathrm{Uniform}[1,2]\) discussed above.

\section{A finite two-output certificate}\label{sec:certificate}
We give explicit fixed-rate and optimized capacity-gap bounds for \(\tfrac12\Exp(1)+\tfrac12\Exp(2)\). The proof combines the two-output representation in Lemma~\ref{m:lem:pair}, an explicit full-feedback input, and a rational certificate using Bernstein coefficients.

\subsection{The two-rate example}
Fix \(S\sim\frac12\Exp(1)+\frac12\Exp(2)\) and put
\[
 L(s)=\E e^{-sS}=\frac{1}{2(s+1)}+\frac{1}{s+2}.
\]
Use the integer coefficients \(c_{tu}\) in Table~\ref{tab:witness-coefficients} to define the bounded function
\begin{equation}
 g(y_1,y_2)=\sum_{t,u}c_{tu}e^{-ty_1-uy_2}.\label{m:eq:g}
\end{equation}
For deterministic \(V=v,X=x\), write \(w=e^{-v}\), \(z=e^{-x}\). Direct integration over the shared service gives
\begin{align}
 \E[g(Y_1,Y_2)\mid v,x]&=P(w,z),\label{m:eq:P}\\
 P(w,z)&=\sum_{t,u}c_{tu}w^tL(u)K_{tu}(z),\nonumber\\
 K_{tu}(z)&=\frac12\sum_{r\in\{1,2\}}r\left[
 \frac{z^u}{t+r-u}-\frac{u z^{t+r}}{(t+r)(t+r-u)}\right].\label{m:eq:kernel}
\end{align}
Every listed index avoids \(u=t+1,t+2\), so denominators are nonzero. For clarity, \eqref{m:eq:kernel} comes from
\[
 K_{tu}(e^{-x})=\int_0^x e^{-ts-u(x-s)}f_S(s)\,ds
                 +\int_x^\infty e^{-ts}f_S(s)\,ds.
\]
The independent \(S_2\) contributes \(L(u)\).

\textbf{Bernstein coefficient bound.} A polynomial is bounded below on a box by its smallest coefficient in the Bernstein basis \cite{Garloff86}. In the tensor Bernstein basis of degrees \((4,12)\),
\[
 P(w,z)=\sum_{i=0}^4\sum_{j=0}^{12}b_{ij}
 \binom4i w^i(1-w)^{4-i}\binom{12}jz^j(1-z)^{12-j},
 \qquad b_{ij}\ge0.
\]
All 65 coefficients are exact rational numbers. They are included in the JSON certificate and recomputed from the integer table by the checker \path{verification/mixtures/verify_certificate.py}. If \(P(w,z)=\sum p_{ab}w^az^b\), the computation is simply
\[
 b_{ij}=\sum_{a\le i,\,b\le j}p_{ab}
 \frac{\binom ia}{\binom4a}\frac{\binom jb}{\binom{12}b}.
\]
Thus \(P\ge0\) on the entire unit square, not merely on a numerical grid. By conditioning, \emph{every} pair law in Lemma~\ref{m:lem:pair}, with or without a mean constraint, satisfies \(\E_Pg\ge0\).

For \(Q=\Exp(1/2)^{\otimes2}\) the same coefficients give
\[
 \E_Qg=\sum_{t,u}\frac{c_{tu}}{(1+2t)(1+2u)}
 =-\frac{19995623573}{1158366825},\qquad
 \operatorname{osc}(g)\le\sum_{t,u}|c_{tu}|=10000003.
\]
Consequently,
\begin{equation}
 \TV(P,Q)\ge\frac{19995623573}{11583671725100475}>10^{-6},
 \qquad D(P\Vert Q)\ge2\cdot10^{-12}.\label{m:eq:TV}
\end{equation}
Here \(\TV=\sup_A|P(A)-Q(A)|\), and Pinsker's inequality uses natural logarithms. Numerical linear programming found the candidate; only exact rational checks are used in the certificate.

\subsection{From the certificate to fixed-rate and optimized gaps}
\begin{theorem}\label{m:thm:quant}
For the equal mixture of rates \(1,2\),
\[
 C^{\FF}(1/2)-C^{\WF}(1/2)\ge\frac1{2\cdot10^{12}},\qquad
 C^{\FF}-C^{\WF}\ge\frac{49}{10^{14}}.
\]
The full-feedback optimized capacity is
\[
 C^{\FF}=e^{-H(S)},\qquad
 H(S)=\frac54+\log2-\frac98\log3,
 \qquad C^{\FF}\approx0.4930186107.
\]
\end{theorem}
\begin{proof}
For \(Q_\lambda=\Exp(\lambda)^{\otimes2}\) and any admissible pair,
\[
 H(P)=-2\log\lambda+\lambda\E(Y_1+Y_2)-D(P\Vert Q_\lambda).
\]
At \(\lambda=1/2\), \eqref{m:eq:TV} makes the last term at least \(2\cdot10^{-12}\), uniformly over all pair inputs. Sum over disjoint pairs in a length-\(n\) weak-feedback code. For an odd leftover output, the corresponding one-dimensional relative-entropy term is simply nonnegative. Therefore
\[
 H(Y^n)\le-n\log\lambda+\lambda\E d_n
                   -2\lfloor n/2\rfloor10^{-12}.
\]
Using \(\E d_n\le n/\lambda\), \(H(Y^n\mid M)=nH(S)\), and Fano's inequality yields
\[
 C^{\WF}(1/2)\le C^{\FF}(1/2)-\tfrac12\,10^{-12}.
\]

For optimization, direct integration with \(u=e^{-s}\) gives
\[
 H(S)=\frac34-\int_0^1(1/2+u)\log(1/2+u)\,du
      =\frac54+\log2-\frac98\log3.
\]
The global envelope \(f(\lambda)=\lambda[1-\log\lambda-H(S)]\) has unique maximizer \(\lambda_*=e^{-H(S)}\in(49/100,1/2)\). It is attained by full feedback since \(\lambda_*<1\).

The same witness gives \(\TV(P,Q_\lambda)>10^{-6}\) uniformly on \(I=[49/100,1/2]\). This is checked exactly: multiply
\[
 -\sum_{t,u}c_{tu}\frac{\lambda^2}{(\lambda+t)(\lambda+u)}
       -\frac{10000003}{10^6}
\]
by the positive denominator \(D(\lambda)=\prod_{j=1}^{12}(\lambda+j)^2\), cancel the factors with \(t=0\) or \(u=0\), and substitute \(\lambda=49/100+x/100\). All Bernstein coefficients of the resulting polynomial on \([0,1]\) are positive. Thus throughout \(I\),
\[
 C^{\WF}(\lambda)\le f(\lambda)-\lambda10^{-12}
 \le C^{\FF}-49/10^{14}.
\]
Outside \(I\), monotonicity on either side of \(\lambda_*\) bounds \(f\) by the larger of \(f(49/100)\) and \(f(1/2)\). Exact rational logarithm enclosures establish
\[
 f(493/1000)-\max\{f(49/100),f(1/2)\}>10^{-6}.
\]
Since \(C^{\FF}\ge f(493/1000)\), this outside deficit is larger than \(49/10^{14}\). Combining both regions proves the optimized assertion. The same checker verifies the logarithm bounds with an explicit series remainder.
\end{proof}

\subsection{Coefficients of the two-output witness}
The omitted coefficients in \eqref{m:eq:g} are zero. The same coefficients and the derived rational Bernstein coefficients are provided in \texttt{verification/mixtures/witness\_certificate.json}.
\begin{center}
\begin{minipage}{0.9\linewidth}
\centering
\refstepcounter{table}\label{tab:witness-coefficients}
{\small Table~\thetable. Nonzero integer coefficients of the two-output witness in \eqref{m:eq:g}.\par}
\smallskip
\begin{tabular}{rrr@{\qquad\qquad}rrr}
\toprule
\(t\)&\(u\)&\(c_{tu}\)&\(t\)&\(u\)&\(c_{tu}\)\\\midrule
0&3&-46918&2&2&12785\\
0&4&178750&2&5&-66137\\
0&5&-234865&2&7&-241155\\
0&7&216674&2&11&625293\\
0&9&-275358&3&1&-207\\
0&10&-1422453&3&2&7350\\
0&12&1922822&3&8&-234132\\
1&1&563&3&12&259136\\
1&4&16329&4&1&1053\\
1&5&-48771&4&2&2008\\
1&8&423750&4&3&-97833\\
1&9&1144598&4&4&188807\\
1&12&-2219863&4&7&-108883\\
2&1&-3510&&&\\\bottomrule
\end{tabular}
\end{minipage}
\end{center}

The checker named above reconstructs the polynomial with rational arithmetic. It checks the Bernstein coefficients, the target expectation, and the bounds on the rate interval and logarithms. Reproduction instructions are included with the code.

\section{A finite-order boundary criterion}\label{sec:boundary}
A service density that vanishes at zero to a finite positive order can give a strict gap between weak and full feedback. The argument uses the sufficient comparison criterion of Aptel and Tchamkerten \cite{AT} and the boundary behavior of the entropy variation.

\subsection{Assumptions on the density}\label{boundary:density-assumptions}
We use the continuous-time model of Section~\ref{s:sec:model}, with service density \(f\) on \([0,\infty)\).

For some integer \(p\ge1\) and real \(r\ge1\), assume that:
\begin{enumerate}
\item \(f\) is a probability density in \(C^{p+1}([0,\infty))\), is bounded, and is strictly positive for \(x>0\).
\item \(f^{(j)}(0)=0\) for \(0\le j<p\), and \(d:=f^{(p)}(0)>0\).
\item For a finite constant \(C\) and every \(x>0\),
\[
-\log f(x)\le C(1+x^r+|\log x|).
\]
\item For \(0\le j\le p+1\),
\[
\int_0^\infty (1+x^r+|\log x|)|f^{(j)}(x)|\,dx<\infty,
\]
and \((1+x^r)|f^{(j)}(x)|\to0\) as \(x\to\infty\) for \(0\le j\le p\).
\end{enumerate}
The bounded density and finite mean imply finite differential entropy.

For this appendix abbreviate \(A_S\) and \(B_S\) from Section~\ref{sec:public} by \(A\) and \(B\). Thus the full-feedback formula and weak-feedback bound read
\begin{align}
C^{\FF}(\lambda)&=\lambda[A(1/\lambda-\E S)-H(S)],\label{b:ff}\\
C^{\N}(\lambda)&\le C^{\WF}(\lambda)\le\lambda[B(1/\lambda-\E S)-H(S)].\label{b:wf}
\end{align}

\subsection{Attainment and the shape of weak-feedback idle times}
\begin{lemma}\label{b:compact}
For bounded continuous \(f\) that is positive on \((0,\infty)\) and has positive finite mean, \(A(m)\) and \(B(m)\) are attained and finite, are concave and continuous for \(m>0\), and are upper semicontinuous at \(m=0\), where both equal \(H(S)\).
\end{lemma}
\begin{proof}
The \(W\) feasible set is weakly compact by its moment bound and lower semicontinuity of cost. For \(X\), write \(c(x)=\E(x-S)_+\). This is continuous and nonnegative, and \(x\le c(x)+\E S\), so \(\E X\le m+\E S\). The cost sublevel set is closed and tight and hence compact. The corresponding output maps are weakly continuous. Output densities are bounded by \(\|f\|_\infty\) and output means by \(m+\E S\).

The mean need not converge with the laws, so we keep its common upper bound in the entropy estimate. For \(P_j\Rightarrow P\) with densities bounded by a common constant and mean at most \(L\), compare with \(q_\eta(y)=\eta e^{-\eta y}\). Lower semicontinuity of relative entropy gives, for each \(\eta>0\),
\[
\limsup_j H(P_j)\le H(P)+\eta(L-\E_PY).
\]
Letting \(\eta\downarrow0\) proves the assertion. All entropies are finite: bounded densities give a lower bound, and the exponential entropy bound gives an upper bound. This argument gives attainment and upper semicontinuity for convergent budgets. Mixing input laws proves concavity, and a finite concave function is continuous on \((0,\infty)\). At zero, \(W=0\); also \(c(x)>0\) for \(x>0\) because \(f>0\) there, so the only zero-cost \(X\) is zero. Thus both zero-budget values equal \(H(S)\).
\end{proof}

\begin{lemma}\label{b:idle}
Under the assumptions of Section~\ref{boundary:density-assumptions}, suppose \(Z=(X-S_1)_+\) with \(X\) independent of \(S_1\) and finite almost surely. Then
\[
P_Z=\alpha\delta_0+k(w)\,dw,\quad
\alpha=\E\overline F(X)>0,\quad
k(w)=\E[f(X-w)\mathbf1_{\{X>w\}}],\quad w>0.
\]
The density \(k\) is bounded and continuous. If \(\Pr(X>0)>0\), there is \(b>0\) such that \(k(w)>0\) for every \(0<w<b\).
\end{lemma}
\begin{proof}
Condition on \(X=x\). The change of variables \(w=x-S_1\) gives the density and zero atom. The survival function is positive at every finite \(x\), so \(\alpha>0\). Extend \(f\) to zero on negative arguments. Since \(f(0)=0\), the extension is continuous and bounded; dominated convergence proves continuity of \(k\). Choose \(b>0\) with \(\Pr(X>b)>0\). For \(w\in(0,b)\), the integrand is positive whenever \(X>b\).
\end{proof}

\subsection{The boundary contradiction}
\begin{lemma}[Local stationarity]\label{b:stationary}
Let an independent nonnegative input \(Z\) attain \(A(m)\), and suppose it has a continuous density component \(k\) that is positive on \((0,b)\). Let \(q\) be the density of \(Z+S\), and suppose \(Z\) has a positive atom \(\alpha\) at zero. Set
\[
g(y)=-\log q(y),\qquad J(w)=\int_0^\infty f(s)g(w+s)\,ds.
\]
Under the assumptions of Section~\ref{boundary:density-assumptions}, \(J(w)=a+\beta w\) throughout \((0,b)\) for some real \(a,\beta\).
\end{lemma}
\begin{proof}
We have \(q(y)\ge\alpha f(y)>0\) for \(y>0\) and \(q\le\|f\|_\infty\). Thus \(g\) is continuous on \((0,\infty)\) and is bounded in absolute value by a constant times \(1+y^r+|\log y|\). In particular \(J\) is finite and continuous for \(w>0\).

Take any smooth compactly supported \(\varphi\) in \((0,b)\) with \(\int\varphi=\int w\varphi(w)\,dw=0\). For sufficiently small positive or negative \(t\), replacing \(k\) by \(k+t\varphi\) preserves nonnegativity, total mass, and mean. This is a feasible full-feedback input perturbation even if it does not arise from weak feedback. Write \(v=f*\varphi\). Since \(|\varphi|\le Kk\) on its compact support, \(|v|\le Kq\). Therefore differentiation of entropy at \(t=0\) is justified by dominated convergence, and
\[
0=\left.\frac{d}{dt}H(q+tv)\right|_{t=0}
=-\int v(y)\log q(y)\,dy
=\int \varphi(w)J(w)\,dw.
\]
Fubini is valid since \(\int q|\log q|<\infty\). The annihilator of compactly supported test functions with zero zeroth and first moments is the span of \(1,w\). This proves the affine identity, first as distributions and then pointwise by continuity.
\end{proof}

\begin{theorem}[Finite-order boundary obstruction]\label{b:main}
Under the assumptions of Section~\ref{boundary:density-assumptions}, \(B(m)<A(m)\) for every \(m>0\). Consequently,
\[
C^{\N}(\lambda)\le C^{\WF}(\lambda)<C^{\FF}(\lambda)
\quad\text{for every }0<\lambda<\mu.
\]
\end{theorem}
\begin{proof}
Suppose \(B(m)=A(m)\), and choose an attaining \(X\) by Lemma~\ref{b:compact}. If \(X=0\) almost surely, then \(B(m)=H(S)<A(m)\): a nonconstant binary input with positive mean at most \(m\) has positive mutual information with its sum with \(S\). Thus \(\Pr(X>0)>0\).

Let \(Z=(X-S_1)_+\). Lemma~\ref{b:idle} supplies an atom \(\alpha>0\) at zero and a continuous positive density on \((0,b)\). Equality of the bounds makes \(Z\) a full-feedback entropy maximizer. Lemma~\ref{b:stationary} therefore gives an affine score \(J\) on \((0,b)\).

But \(q(y)=\E f(y-Z)\to0\) as \(y\downarrow0\), by dominated convergence with the zero extension of \(f\). Hence \(g(y)=-\log q(y)\to+\infty\).

To differentiate \(J\), write it as \(\int_w^\infty f(y-w)g(y)\,dy\) and differentiate the kernel. Boundary terms vanish through order \(p\) because \(f^{(j)}(0)=0\) for \(j<p\). At the next derivative,
\begin{equation}
J^{(p+1)}(w)=(-1)^{p+1}\left[d\,g(w)+\int_0^\infty f^{(p+1)}(s)g(w+s)\,ds\right].\label{b:boundary}
\end{equation}
The regularity and weighted integrability assumptions justify these differentiations and the vanishing boundary terms at infinity. Moreover, for \(0<w<1\), the absolute value of \(g(w+s)\) is bounded by \(K(1+s^r+|\log s|)\), uniformly in \(w\). The integral in \eqref{b:boundary} is therefore uniformly bounded as \(w\downarrow0\).

Since \(d>0\) and \(g(w)\to+\infty\), \eqref{b:boundary} is unbounded as \(w\downarrow0\). This contradicts \(J^{(p+1)}=0\) on \((0,b)\), because \(p+1\ge2\). Thus \(B(m)<A(m)\). Equations~\eqref{b:ff}--\eqref{b:wf} give the operational conclusion.
\end{proof}

\subsection{Rate optimization and examples}
\begin{corollary}\label{b:optimized}
Under the assumptions of Section~\ref{boundary:density-assumptions}, the rate-optimized capacities satisfy \(C^{\N}\le C^{\WF}<C^{\FF}\).
\end{corollary}
\begin{proof}
Let \(U(\lambda)=\lambda[B(1/\lambda-\E S)-H(S)]\). It is continuous on \((0,\mu)\) and satisfies \(0\le U(\lambda)<C^{\FF}(\lambda)\) there. At \(\lambda\downarrow0\), both are bounded above by \(\lambda[1-\log\lambda-H(S)]\to0\). At \(\lambda\uparrow\mu\), Lemma~\ref{b:compact} gives \(A(m)\to H(S)\) and hence both quantities tend to zero. Extend both to zero at the endpoints. They are continuous on the compact interval \([0,\mu]\), and \(C^{\FF}\) is positive at an interior rate. If \(\max U=0\) the conclusion is immediate. Otherwise \(U\) attains its maximum at some interior \(\lambda_0\), where
\[
C^{\WF}\le\max U=U(\lambda_0)<C^{\FF}(\lambda_0)\le C^{\FF}.
\]

\end{proof}

\begin{table}[htbp]
\centering
\small
\caption{Service densities satisfying the boundary criterion. The orders \(p\) and tail exponents \(r\) are as in Section~\ref{boundary:density-assumptions}.}
\label{tab:boundary-examples}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.45\linewidth}>{\raggedright\arraybackslash}p{0.20\linewidth}@{}}
\toprule Family & Density or construction & Parameters\\\midrule
Erlang, integer \(k\ge2\) & \(f(x)=\nu^k x^{k-1}e^{-\nu x}/(k-1)!\) & \(p=k-1\), \(r=1\)\\[4pt]
Hypoexponential & \(S=\sum_{i=1}^k E_i\), independent \(E_i\sim\mathrm{Exp}(\nu_i)\), \(k\ge2\) & \(p=k-1\), \(r=1\)\\[4pt]
Finite phase-type with \(f(0)=0\) & \(f(x)=\alpha e^{Tx}t\), \(t=-T\mathbf1\), proper absorption and no atom at zero & first nonzero Taylor order \(p\ge1\), \(r=1\)\\[4pt]
Weibull, integer \(k\ge2\) & \(f(x)=k x^{k-1}e^{-x^k}\) & \(p=k-1\), \(r=k\)\\[4pt]
Beta prime, integer \(k\ge2\), \(b>1\) & \(f(x)=x^{k-1}(1+x)^{-k-b}/\mathrm B(k,b)\) & \(p=k-1\), \(r=1\)\\\bottomrule
\end{tabular}
\end{table}
Table~\ref{tab:boundary-examples} lists examples. For Erlang, Weibull and beta prime, the stated properties follow directly from the density and its derivatives. In the beta-prime case \(f^{(j)}(x)=O(x^{-b-1-j})\), so the required weight \(1+x+|\log x|\) is integrable when \(b>1\).

For the matrix-exponential representation of phase-type laws, see Neuts \cite{Neuts81}. For a proper finite phase-type density, analyticity and nonnegativity imply a finite first nonzero Taylor coefficient at zero. If \(f(0)=0\), its order is positive and its coefficient is positive. A fixed admissible path to absorption gives a lower bound \(c x^{\ell-1}e^{-Mx}\) on the density. Matrix exponential derivatives have exponentially decaying polynomial bounds. These facts verify positivity, the logarithmic bound, and weighted derivative integrability. The criterion includes repeated or unequal phase rates, branching and cycles when \(f(0)=0\).

\subsection{The phase-type calculation}
For a sum of exponentials, define \(T_\nu g(w)=\int_0^\infty \nu e^{-\nu s}g(w+s)\,ds\). Then \((1-D/\nu)T_\nu g=g\), where \(D=d/dw\). The score is \(J=T_{\nu_1}\cdots T_{\nu_k}g\), so if \(J=a+\beta w\) on \((0,b)\),
\[
g=\prod_i(1-D/\nu_i)J=a+\beta(w-\E S)
\]
on that interval, directly contradicting \(g(w)\to\infty\) at zero. For Erlang shape two and rate one this is simply \(g=J-2J'+J''\).

More generally the phase-type transform is \(L_S(z)=P(z)/Q(z)\). The state-space resolvent yields \(Q(-D)J=P(-D)g\) in distributions. If \(J\) is affine, this is a nonzero constant-coefficient ODE for \(g\) with polynomial forcing. Its solutions extend finitely to zero, again contradicting the boundary divergence. This provides a second analytic route for the phase-type subclass. The main proof above also covers the nonrational Weibull and beta-prime examples.

\section{An alternative negative-moment obstruction}\label{app:negative}
Here is another proof for the two-rate example. The inverse of the tail equation gives a negative value for a moment that must be nonnegative.
\begin{theorem}\label{e:thm:hyperexp}
For \(S\sim\tfrac12\Exp(1)+\tfrac12\Exp(2)\) at \(\lambda=1/2\),
\[
 C^{\N}(1/2)\le C^{\WF}(1/2)<C^{\FF}(1/2),
\]
although \(A_S(5/4)=B_S(5/4)\). This appendix supplies an alternative qualitative proof; Appendix~\ref{sec:certificate} gives a quantitative bound.
\end{theorem}
\begin{proof}
The maximum joint entropy of two nonnegative outputs with mean sum at most \(4\) is \(2(1+\log2)\), uniquely attained by independent \(\Exp(1/2)\) variables. By Lemma~\ref{m:lem:pair}, it suffices to exclude that output pair from the feasible set at \(m=5/4\).

Suppose such a pair exists, and put \(R=(X-S_1)_+\). Deconvolution by the strictly positive Laplace transform of \(S_2\) shows that \(R\) is independent of \(Y_0=V+S_1\), with the idle law in Proposition~\ref{f:equalbenchmark}. Deconvolution of \(Y_0\) similarly fixes the law of \(V\) to that idle law. Write
\[
 L_Y(t)=\frac1{2t+1},\qquad
 \overline F_W(r)=\frac35e^{-r/2}+\frac1{15}e^{-4r/3}\quad(r\ge0).
\]
For \(t\ge0\), define the bounded right-continuous function
\(N_t(r)=\E[e^{-tV}\boldsymbol1_{\{X>r\}}]\). The assumed independence implies
\begin{equation}
 \int_0^\infty e^{-ts}f_S(s)N_t(r+s)\,ds
 =L_Y(t)\overline F_W(r),\qquad r\ge0.\label{e:eq:tail-convolution}
\end{equation}
Its unique bounded solution is
\begin{equation}
 N_t(r)=L_Y(t)\left\{
 \frac{3e^{-r/2}}{5L_S(t+1/2)}+
 \frac{e^{-4r/3}}{15L_S(t+4/3)}\right\}.\label{e:eq:tail-solution}
\end{equation}
To see uniqueness, put \(I_q(r)=\int_0^\infty e^{-qs}N_t(r+s)\,ds\). It satisfies \(I_q'=qI_q-N_t\) almost everywhere. Apply \((D-t-1)(D-t-2)\) to \(\tfrac12 I_{t+1}+I_{t+2}\), where \(D=d/dr\). This reduces \eqref{e:eq:tail-convolution} to a first-order equation whose homogeneous solution is a multiple of \(e^{(t+4/3)r}\). Boundedness excludes that term. Substitution of the two decaying exponentials gives \eqref{e:eq:tail-solution}. The argument also holds distributionally for a merely bounded \(N_t\), and right continuity determines the value at zero.

It follows that the Laplace transform of the nonnegative finite measure \(\Pr(V\in dv,X=0)\) must be
\begin{align*}
 R_0(t)&=L_W(t)-N_t(0)\\
 &=\frac19-\frac1{5(6t+11)}-\frac4{585(3t+8)}
   +\frac4{15(3t+4)}-\frac{187}{1755(2t+1)}.
\end{align*}
But exact differentiation gives
\[
 \E[V\boldsymbol1_{\{X=0\}}]=-R_0'(0)=-\frac{9061}{52272}<0,
\]
an impossibility. Differentiation at zero is justified by \(\E V=5/4<\infty\). This excludes equality in the attained two-letter entropy maximum and proves the strict operational inequality.
\end{proof}

\section*{Proof and verification files}\label{sec:downloads}
\addcontentsline{toc}{section}{Proof and verification files}
Two archives are available on \href{https://zenodo.org/records/24238217}{Zenodo}.
\begin{itemize}
\item The \href{https://zenodo.org/records/24238217/files/fifo_feedback_classification_proof_package-2.zip?download=1}{verification package} contains the LaTeX source, the appendix programs and certificates, and the Lean archive under \path{lean/}.
\item The \href{https://zenodo.org/records/24238217/files/fifo-feedback-lean-2.zip?download=1}{Lean archive} contains the standalone Lean project and its replay instructions.
\end{itemize}
The Lean formalization covers the no-feedback versus full-feedback capacity classification. The weak-feedback bounds and independent appendix results have separate proofs in the text. The entry points in the \texttt{FifoFeedback} namespace are
\begin{center}
\begin{tabular}{@{}ll@{}}
Continuous, fixed rate & \texttt{continuousFixedRateClassification} \\
Continuous, optimized & \texttt{continuousOptimizedClassification} \\
Slotted, fixed rate & \texttt{slottedFixedRateClassification} \\
Slotted, optimized & \texttt{slottedOptimizedClassification}
\end{tabular}
\end{center}
The archive includes the build commands, \texttt{Audit.lean}, and its output in \texttt{AXIOMS.txt}. The four results use \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\paragraph{Use of AI tools.}
The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.1 Sol and GPT-6 Astra. The author is responsible for the content.

\thispagestyle{contactpage}
\end{document}